\documentclass[11pt]{article}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{geometry}
\usepackage{setspace}
\newcommand{\Sha}{\operatorname{Sha}}
\newcommand{\Sel}{\operatorname{Sel}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Aut}{\operatorname{Aut}}

\begin{document}

\begin{titlepage}
\thispagestyle{empty}
\vspace*{0.15\textheight}
\begin{center}
{\LARGE \textbf{Endomorphism constraints on the Poonen--Stoll\\[0.3em]
obstruction and $2$-Selmer parity}}\\[2.5em]
{\Large Song Fei}\\[1.2em]
{\large Institute of Theoretical Physics, Grand Genius Group, Beijing, China}\\[1.0em]
{\large Email: songfei19860810@163.com}
\end{center}
\end{titlepage}

\title{Endomorphism constraints on the Poonen--Stoll obstruction and $2$-Selmer parity}
\author{Song Fei}
\date{}
\maketitle

\begin{abstract}
Let $(A,\lambda)/K$ be a principally polarised abelian variety over a number field, with Cassels--Tate pairing $\langle\cdot,\cdot\rangle_\lambda$ on the non-divisible quotient $\Sha_{\mathrm{nd}}(A/K)$ and Poonen--Stoll obstruction class $c_\lambda\in\Sha_{\mathrm{nd}}(A/K)[2]$. We show that $c_\lambda=0$ whenever $\Aut_K(A,\lambda)$ contains a finite odd-order subgroup $G$ with vanishing norm $\sum_{\sigma\in G}\sigma=0$ in $\End_K(A)$. Without assuming odd-order automorphisms, let $R_2\subset\End_K(A)\otimes\mathbb{Z}_2$ be a unital $\dagger$-stable $\mathbb{Z}_2$-subalgebra for the Rosati involution $\dagger$. If $R_2$ admits no odd-dimensional $\dagger$-self-dual simple $\mathbb{F}_2$-module, then $\langle c_\lambda,c_\lambda\rangle_\lambda=0$; hence $|\Sha_{\mathrm{nd}}(A/K)[2^\infty]|$ is a square and, when $(A,\lambda)$ is a curve Jacobian, the curve has evenly many deficient places. By contrast, if every simple $(R_2\otimes_{\mathbb{Z}_2}\mathbb{Q}_2)$-module has even $\mathbb{Q}_2$-dimension, then the $2^\infty$-Selmer corank $r_{2^\infty}(A/K)$ is even, producing a parity mismatch with $\dim_{\mathbb{F}_2}\Sel_2(A/K)-\dim_{\mathbb{F}_2}A(K)[2]$ whenever $|\Sha_{\mathrm{nd}}(A/K)[2^\infty]|$ is non-square. Explicit families---$\mathbb{Q}$-simple genus-$2$ Jacobians arising as quadratic twists of a curve with a rational order-$4$ automorphism, odd-order cyclic covers of smooth conics, and quadratic twists of $J_0(23)$---establish sharpness and realise each regime; in the full quadratic-twist family of this genus-$2$ curve (ordered by ramification), the parity mismatch occurs with exact density one half. 
\end{abstract}

\subsubsection*{2020 Mathematics Subject Classification}
Primary: 11G10, 11G30; Secondary: 14K15, 14H40.

\subsubsection*{Keywords}
Cassels--Tate pairing, Poonen--Stoll obstruction, Selmer parity,
deficient places, Rosati involution, real multiplication, quadratic twists.

\section{Introduction}

The failure of the Cassels--Tate pairing $\langle\cdot,\cdot\rangle_\lambda$ on the non-divisible quotient $\Sha_{\mathrm{nd}}(A/K)$ of the Tate--Shafarevich group of a principally polarised abelian variety $(A,\lambda)$ over a number field $K$ to be strictly alternating is governed by a single class $c_\lambda\in\Sha_{\mathrm{nd}}(A/K)[2]$ satisfying $\langle x,x\rangle_\lambda=\langle x,c_\lambda\rangle_\lambda$ for all $x\in\Sha_{\mathrm{nd}}(A/K)$ [21]. Writing $\delta\in\{0,1\}$ for the unique integer such that $\langle c_\lambda,c_\lambda\rangle_\lambda\equiv\frac{\delta}{2}\pmod{\mathbb{Z}}$, the condition $\langle c_\lambda,c_\lambda\rangle_\lambda=0$ is equivalent to $\delta=0$ and hence to $|\Sha_{\mathrm{nd}}(A/K)[2^\infty]|$ being a square.\par
Throughout, a \emph{curve} over $K$ means a smooth projective geometrically integral curve of genus $g\ge 1$. For a curve $C/K$ of genus $g$, a place $v$ of $K$ is called \emph{deficient} if $C$ admits no $K_v$-rational divisor of degree $g-1$.\par
Let $\dagger$ denote the Rosati involution on $\End_K(A)$ (extended to $\End_K(A)\otimes\mathbb{Z}_2$) induced by $\lambda$, and write $\Aut_K(A,\lambda)$ for the group of $K$-automorphisms $\sigma$ of $A$ preserving $\lambda$ (i.e., $\sigma^\dagger=\sigma^{-1}$). For any finite left module $S$ over a unital $\dagger$-stable $\mathbb{Z}_2$-subalgebra $R_2\subset\End_K(A)\otimes\mathbb{Z}_2$, the twisted Pontryagin dual $S^\wedge:=\operatorname{Hom}_{\mathbb{Z}}(S,\mathbb{Q}_2/\mathbb{Z}_2)$ carries the left $R_2$-action $(r\cdot f)(s):=f(r^\dagger s)$; a simple $R_2$-module $S$ is called $\dagger$-self-dual if $S\cong S^\wedge$. Representation-theoretic constraints on the simple $\mathbb{F}_2$-modules of $R_2$ (i.e., simple left $(R_2/2R_2)$-modules) then force conclusions on $\delta$ without assuming finiteness of $\Sha$.

\bigskip 
\noindent\textbf{Theorem A.} Let $(A,\lambda)/K$ be a principally polarised abelian variety over a number field. \begin{enumerate} \item If there exists a finite subgroup $G\subset\Aut_K(A,\lambda)$ of odd order with $N_G=\sum_{\sigma\in G}\sigma=0$ in $\End_K(A)$, then $c_\lambda=0$. \item If there exists a unital $\dagger$-stable $\mathbb{Z}_2$-subalgebra $R_2\subset\End_K(A)\otimes\mathbb{Z}_2$ admitting no odd-dimensional $\dagger$-self-dual simple $\mathbb{F}_2$-module, then $\langle c_\lambda,c_\lambda\rangle_\lambda=0$. \end{enumerate} In either case, $|\Sha_{\mathrm{nd}}(A/K)[2^\infty]|$ is a square. When $(A,\lambda)$ is the Jacobian of a curve $C/K$, the number of deficient places of $C$ is even.\par
Part~(1) yields strict alternation from the $G$-invariance of $c_\lambda$ and the vanishing of $N_G$. The conclusion of Part~(2) is strictly weaker: vanishing of $\langle c_\lambda,c_\lambda\rangle_\lambda$ need not imply $c_\lambda=0$ (see Remark~3.4). For any finite abelian subgroup $G\subset\Aut_K(A,\lambda)$, its $2$-Sylow subgroup acts trivially on every simple $\mathbb{F}_2[G]$-module (Remark~2.2); passing to arbitrary unital $\dagger$-stable $\mathbb{Z}_2$-subalgebras is therefore essential whenever $\Aut_K(A,\lambda)$ has no non-trivial odd-order subgroup (for instance, when $\Aut_K(A,\lambda)=\{\pm1\}$). When $R_2$ is maximal at $2$, this encompasses real multiplication (every prime above $2$ of even residue degree), complex multiplication (every $\dagger$-fixed prime above $2$ of even residue degree, including mixed decompositions as in Example~3.5), and quaternion multiplication (Corollary~3.3).\par
While Theorem~A controls $\delta$ via the integral theory of $R_2$, the rational algebra $R_2\otimes_{\mathbb{Z}_2}\mathbb{Q}_2$ controls the $\mathbb{Z}_2$-corank $r_{2^\infty}(A/K)$ of $\Sel_{2^\infty}(A/K)$. Writing $s_2(A/K):=\dim_{\mathbb{F}_2}\Sel_2(A/K)-\dim_{\mathbb{F}_2}A(K)[2]$ for the reduced $2$-Selmer rank, the Kummer sequence couples the two invariants through the exact identity \[ s_2(A/K)=r_{2^\infty}(A/K)+\dim_{\mathbb{F}_2}\Sha_{\mathrm{nd}}(A/K)[2], \] and hence $s_2(A/K)\equiv r_{2^\infty}(A/K)+\delta\pmod{2}$ (cf.\ [17, proof of Theorem~10.20]). Consequently, a dimension discrepancy between the rational and integral layers of $R_2$ (arising, for instance, from ramification at $2$, as in $R_2=\mathbb{Z}_2[i]$) turns $\delta=1$ into a parity mismatch between even $r_{2^\infty}(A/K)$ and odd $s_2(A/K)$.

\bigskip 
\noindent
\textbf{Theorem B.} Let $(A,\lambda)/K$ be a principally polarised abelian variety over a number field. If there exists a unital $\dagger$-stable $\mathbb{Z}_2$-subalgebra $R_2\subset\End_K(A)\otimes\mathbb{Z}_2$ such that every simple $(R_2\otimes_{\mathbb{Z}_2}\mathbb{Q}_2)$-module has even $\mathbb{Q}_2$-dimension, then $r_{2^\infty}(A/K)$ is even and \[ s_2(A/K)\equiv \delta\pmod{2}. \] In particular, $\delta=1$ if and only if $s_2(A/K)$ is odd (in which case $R_2$ admits an odd-dimensional $\dagger$-self-dual simple $\mathbb{F}_2$-module). When $(A,\lambda)$ is the Jacobian of a curve $C/K$, the parity of $s_2(J(C)/K)$ coincides with the parity of the number of deficient places of $C$.\par
When every simple $\mathbb{F}_2$-module of $R_2$ has even dimension, one obtains $\delta=0$ and evenness of both $r_{2^\infty}(A/K)$ and $s_2(A/K)$ (Corollary~4.1). More generally, for curve Jacobians, Theorem~B determines the parity of $s_2(J(C)/K)$ directly from local defects without a $2$-descent or $L$-value computation, and for geometrically hyperelliptic curves of genus $g\ge 2$ it reduces quadratic-twist $2$-Selmer parity changes to local deficiency changes (Proposition~4.5). This dichotomy also aligns with the quadratic-twist parity statistics of [17]: the integral hypothesis of Theorem~A(2) forces Morgan's $2$-torsion parity map $\tau\mapsto(-1)^{\dim_{\mathbb{F}_2}A[2]^\tau}$ to be identically~$1$ (Lemma~5.3), whereas when it fails while Theorem~B remains in force, the map can fail to be a homomorphism and the parity mismatch can occur with exact density one half in the full quadratic-twist family ordered by ramification (Proposition~5.4).\par
Three explicit families establish sharpness and realise all regimes of Theorems~A and~B: Proposition~3.6 produces an infinite family of pairwise non-isogenous $\mathbb{Q}$-simple genus-$2$ Jacobians with a rational automorphism of order~$4$ realising the parity mismatch (whose base curve is that of Proposition~5.4, and whose quadratic twists in Proposition~5.1 exhibit $2$-Selmer parity flips and deficiency at a single finite prime); Proposition~4.3 constructs odd-order cyclic covers of smooth conics satisfying Theorem~A(1) and realising any prescribed finite even set of finite places as the exact deficient locus; and Proposition~5.2 shows that all quadratic twists of $J_0(23)$ carry $2$-inert real multiplication, forcing square $|\Sha_{\mathrm{nd}}[2^\infty]|$ and even $r_{2^\infty}$ despite having polarisation-preserving $\mathbb{Q}$-automorphism group $\{\pm1\}$.

\bigskip 
\noindent \textbf{Relation to previous work.} The Cassels--Tate pairing and the obstruction class $c_\lambda$ are developed in [5,13,21]. Parity results for $p^\infty$-Selmer coranks and quadratic twists have been established via Brauer relations, Selmer self-duality, Galois covers, local constants, and Rosati duality in [1,6,7,9,10,11,12,17]. Recent preprints treat equivariant decompositions of $\Sha_{\mathrm{nd}}(A/K)[2^\infty]$ for orders of odd discriminant [24], $G$-covers [15], and functorial Cassels--Tate pairings [18]; a detailed comparison is given in Section~5.3. Whereas the quadratic-refinement and line-bundle methods of [24] and the duality arguments of [1] rely on odd discriminant or a non-trivial Rosati involution, the representation-theoretic criteria here operate directly on arbitrary $\dagger$-stable $\mathbb{Z}_2$-subalgebras and their $\mathbb{Q}_2$-spans.

\bigskip 
\noindent \textbf{Outline.} Section~2 recalls the Cassels--Tate pairing, the Poonen--Stoll structure theorem, the representation theory of unital $\dagger$-stable $\mathbb{Z}_2$-subalgebras, and local deficiency criteria. Sections~3 and~4 prove Theorems~A and~B and develop their consequences and applications. Section~5 studies explicit families, analyses Morgan's parity map and the density of the mismatch, and compares with existing work; Section~6 outlines further directions. 

\section{Preliminaries}

Throughout, $(A,\lambda)/K$ denotes a principally polarised abelian variety over a number field $K$. Recall from Section~1 the Rosati involution $\dagger$ on $\End_K(A)$ (extended to $\End_K(A)\otimes\mathbb{Z}_2$) and the polarisation-preserving automorphism group $\Aut_K(A,\lambda)$. We write $\Sha_{\mathrm{nd}}(A/K):=\Sha(A/K)/\Sha(A/K)_{\mathrm{div}}$ for the non-divisible quotient of the Tate--Shafarevich group, and $\End_K^0(A):=\End_K(A)\otimes_{\mathbb{Z}}\mathbb{Q}$.

\subsection{The Cassels-{}-Tate pairing and the Poonen-{}-Stoll obstruction}

The Cassels--Tate pairing \[ \langle\cdot,\cdot\rangle_\lambda\colon \Sha_{\mathrm{nd}}(A/K)\times\Sha_{\mathrm{nd}}(A/K)\longrightarrow\mathbb{Q}/\mathbb{Z} \] is a non-degenerate, antisymmetric bilinear pairing [5,16]. On each $\ell$-primary component it admits a cohomological description via Galois cohomology of $A[\ell^\infty]$ and flat cohomology of the N\'eron model [13,16]. For each $n\ge 1$, the $2^n$-Selmer group $\Sel_{2^n}(A/K)$ is the subgroup of $H^1(K,A[2^n])$ consisting of classes whose image in $H^1(K_v,A)$ vanishes at every place $v$ of $K$ (equivalently, whose restriction to $H^1(K_v,A[2^n])$ lies in the image of the local Kummer map $A(K_v)/2^n A(K_v)\hookrightarrow H^1(K_v,A[2^n])$); the $2^\infty$-Selmer group is the direct limit $\Sel_{2^\infty}(A/K):=\varinjlim_n\Sel_{2^n}(A/K)$. Since $\Sel_2(A/K)$ is finite, the $2$-torsion subgroup $\Sha(A/K)[2]$ is finite; consequently $\Sha(A/K)[2^\infty]$ is the direct sum of finitely many copies of $\mathbb{Q}_2/\mathbb{Z}_2$ and a finite group, so that $\Sha_{\mathrm{nd}}(A/K)[2^\infty]$ is finite.\par
Because the pairing is antisymmetric, the map $x\mapsto\langle x,x\rangle_\lambda$ vanishes on every odd-primary component and defines a homomorphism $\Sha_{\mathrm{nd}}(A/K)[2^\infty]\to\frac12\mathbb{Z}/\mathbb{Z}$. Non-degeneracy on the finite $2$-group $\Sha_{\mathrm{nd}}(A/K)[2^\infty]$ therefore yields a unique obstruction class $c_\lambda\in\Sha_{\mathrm{nd}}(A/K)[2]$ such that \[ \langle x,x\rangle_\lambda=\langle x,c_\lambda\rangle_\lambda \qquad\text{for all }x\in\Sha_{\mathrm{nd}}(A/K) \] [21, Theorem~5, Corollary~7] (identifying $A$ with $A^\vee$ via $\lambda$). In particular, $c_\lambda=0$ if and only if $\langle\cdot,\cdot\rangle_\lambda$ is strictly alternating. Moreover, as an abstract abelian group, \[ \Sha_{\mathrm{nd}}(A/K)[2^\infty]\cong H\oplus H\oplus(\mathbb{Z}/2\mathbb{Z})^\delta \] for a finite abelian $2$-group $H$ and a unique $\delta\in\{0,1\}$ satisfying $\langle c_\lambda,c_\lambda\rangle_\lambda\equiv\frac{\delta}{2}\pmod{\mathbb{Z}}$ [21, Theorem~8; cf.\ Corollary~9]; thus $|\Sha_{\mathrm{nd}}(A/K)[2^\infty]|$ is a square if and only if $\langle c_\lambda,c_\lambda\rangle_\lambda=0$ (equivalently, $\delta=0$).\par
Recall from Section~1 the notion of a deficient place of a curve $C/K$; only finitely many places of $K$ are deficient [21, \S8]. For the canonically polarised Jacobian $(J(C),\lambda)$, we set $\varepsilon_v(\lambda):=\frac12$ if $v$ is deficient and $\varepsilon_v(\lambda):=0$ otherwise (recording the local contribution at $v$ in [21, \S8, Theorem~11 and Corollary~12]). We then have \[ \sum_v\varepsilon_v(\lambda)\equiv\langle c_\lambda,c_\lambda\rangle_\lambda\pmod{\mathbb{Z}}, \] and hence $\delta\equiv\sum_v 2\varepsilon_v(\lambda)\pmod{2}$ [21, \S8, Corollary~12]. (Although each local quantity $\varepsilon_v(\lambda)$ is defined with respect to the canonical polarisation, by [21, Theorem~8] the invariant $\delta$ depends only on the underlying abelian variety and not on the choice of principal polarisation; consequently $\delta$ agrees with the parity of the number of deficient places of $C$ for any principal polarisation on $J(C)$.)\par
By functoriality of the Cassels--Tate pairing with respect to endomorphisms and the Rosati involution [2,13,16], every $r\in\End_K(A)\otimes\mathbb{Z}_2$ satisfies the adjoint relation \begin{equation} \langle rx,y\rangle_\lambda=\langle x,r^\dagger y\rangle_\lambda \qquad\text{for all }x,y\in\Sha_{\mathrm{nd}}(A/K)[2^\infty]. \tag{2.1} \end{equation}

\subsection{Unital $\dagger$-stable $\mathbb{Z}_{2}$-subalgebras and equivariant
pairings}

Let $R_2$ be a unital $\mathbb{Z}_2$-algebra equipped with an anti-involution $\dagger$. Recall from Section~1 the twisted Pontryagin dual $S^\wedge$ and the notion of $\dagger$-self-dual modules (these definitions extend verbatim to an arbitrary anti-involution $\dagger$). A finite left $R_2$-module $M$ is equipped with a $\dagger$-equivariant non-degenerate pairing if it carries a non-degenerate bilinear pairing $\langle\cdot,\cdot\rangle\colon M\times M\to\mathbb{Q}_2/\mathbb{Z}_2$ satisfying $\langle rx,y\rangle=\langle x,r^\dagger y\rangle$ for all $r\in R_2$ and $x,y\in M$. By~(2.1), whenever $R_2\subset\End_K(A)\otimes\mathbb{Z}_2$ is a unital $\dagger$-stable $\mathbb{Z}_2$-subalgebra, the finite left $R_2$-module $\Sha_{\mathrm{nd}}(A/K)[2^\infty]$ carries such a pairing.

\bigskip 
\noindent
\textbf{Lemma 2.1.} Let $R_2$ be a unital $\mathbb{Z}_2$-algebra with an anti-involution $\dagger$, and assume that $R_2$ admits no odd-dimensional $\dagger$-self-dual simple $\mathbb{F}_2$-module. Let $M$ be a finite left $R_2$-module. \begin{enumerate} \item If $[M:S]=[M:S^\wedge]$ for every finite simple left $R_2$-module $S$, then $|M|$ is a square. \item In particular, if $M$ is equipped with a $\dagger$-equivariant non-degenerate pairing, then the multiplicity equality of~(1) holds automatically, and hence $|M|$ is a square. \end{enumerate}

\bigskip 
\noindent
\textbf{Proof.} Since $R_2$ is a unital $\mathbb{Z}_2$-algebra, every odd prime is invertible in $R_2$; hence every finite left $R_2$-module is a finite $2$-group, and every simple composition factor $S$ of $M$ is annihilated by $2$ (since $2S\subsetneq S$ is an $R_2$-submodule), i.e., is a finite-dimensional $\mathbb{F}_2$-vector space. Moreover, the functor $(-)^{\wedge}$ on finite left $R_2$-modules is contravariant and exact (by the divisibility of $\mathbb{Q}_2/\mathbb{Z}_2$), preserves cardinality, and satisfies $N^{\wedge\wedge}\cong N$ via evaluation; in particular, $S\mapsto S^\wedge$ is an involution on the set of isomorphism classes of finite simple left $R_2$-modules.\par
For~(1), write $|M|=\prod_S |S|^{[M:S]}$ over the isomorphism classes of simple composition factors of $M$. Since $[M:S]=[M:S^\wedge]$ and $|S^\wedge|=|S|$, each unordered pair $\{S,S^\wedge\}$ with $S\not\cong S^\wedge$ contributes a square factor. Each $\dagger$-self-dual factor $S\cong S^\wedge$ has even $\mathbb{F}_2$-dimension by hypothesis, so $|S|$ is also a square. Therefore $|M|$ is a square.\par
For~(2), since $(r\cdot\langle\cdot,y\rangle)(x)=\langle r^\dagger x,y\rangle=\langle x,ry\rangle$ for all $r\in R_2$ and $x,y\in M$, non-degeneracy and $\dagger$-equivariance imply that $y\mapsto\langle\cdot,y\rangle$ defines an isomorphism of left $R_2$-modules $M\xrightarrow{\sim} M^\wedge$. Dualising a Jordan--H\"older composition series of $M$ via $(-)^{\wedge}$ yields $[M:S]=[M^\wedge:S^\wedge]=[M:S^\wedge]$ for every finite simple left $R_2$-module $S$. Part~(1) then gives the claim. \textbf{Q.E.D.}

\bigskip 
\noindent
When applied to $M=\Sha_{\mathrm{nd}}(A/K)[2^\infty]$, the square cardinality established by Lemma~2.1(2) forces $\delta=0$ in the structure theorem of Section~2.1, yielding the doubled decomposition $\Sha_{\mathrm{nd}}(A/K)[2^\infty]\cong H\oplus H$ as abstract abelian groups (not necessarily as $R_2$-modules).

\bigskip 
\noindent
\textbf{Remark 2.2.} If $G\subset\Aut_K(A,\lambda)$ is a finite abelian group with decomposition $G=G_2\times G_{\mathrm{odd}}$ into its $2$-Sylow and odd-order subgroups, then $G_2$ acts trivially on every simple $\mathbb{F}_2[G]$-module [22]. Let $R:=\operatorname{Im}(\mathbb{Z}_2[G])$ and $R_0:=\operatorname{Im}(\mathbb{Z}_2[G_{\mathrm{odd}}])$ inside $\End_K(A)\otimes\mathbb{Z}_2$. Since $R=R_0[G_2]$ is integral over $R_0$ and every maximal ideal of $R$ contains $g-1$ for all $g\in G_2$ (as $R$ is finite over $\mathbb{Z}_2$, so $2$ lies in every maximal ideal), Lying-Over ensures that there is a unique maximal ideal $\mathfrak{m}$ of $R$ lying over each maximal ideal $\mathfrak{m}_0$ of $R_0$, namely $\mathfrak{m}=\mathfrak{m}_0 R+(g-1)_{g\in G_2}R$, and restriction induces an isomorphism $R_0/\mathfrak{m}_0\xrightarrow{\sim} R/\mathfrak{m}$ of residue fields (preserving $\mathbb{F}_2$-dimension). Moreover, since $\sigma^\dagger=\sigma^{-1}$ preserves both $G_{\mathrm{odd}}$ and $G_2$, the subalgebra $R_0$ is $\dagger$-stable, and $\mathfrak{m}^\dagger=\mathfrak{m}$ if and only if $\mathfrak{m}_0^\dagger=\mathfrak{m}_0$ (and for a commutative ring $R$ the simple module $R/\mathfrak{m}$ is $\dagger$-self-dual if and only if $\mathfrak{m}^\dagger=\mathfrak{m}$, since $\operatorname{Ann}_R((R/\mathfrak{m})^\wedge)=\mathfrak{m}^\dagger$). Consequently, finite abelian subgroups of $\Aut_K(A,\lambda)$ contribute no simple $\mathbb{F}_2$-modules (with their dimensions and $\dagger$-self-duality) beyond those of their odd-order subgroups.

\subsection{Local defects and the index}

Let $C/K$ be a curve of genus $g$ with Jacobian $(J(C),\lambda)$. For a place $v$ of $K$, let $I(C_{K_v})$ denote the index of $C_{K_v}$, i.e., the greatest common divisor of the degrees of all $K_v$-rational divisors on $C_{K_v}$. Since the canonical divisor has degree $2g-2$, one always has $I(C_{K_v})\mid(2g-2)$, and by [21, \S8, \S9.2] the place $v$ is deficient if and only if \[ I(C_{K_v})\nmid(g-1) \qquad\bigl(\text{equivalently, }v_2\bigl(I(C_{K_v})\bigr)>v_2(g-1)\bigr), \] where we adopt the convention $v_2(0)=\infty$ (so that when $g=1$ one has $I(C_{K_v})\mid 0$ and $v$ is never deficient). In particular, when $g$ is even, $v$ is deficient if and only if $I(C_{K_v})$ is even.\par
At an archimedean place $v$, complex places have $I(C_{K_v})=1$ and are never deficient, while a real place has $I(C_{K_v})=1$ if $C(K_v)\neq\emptyset$ and $I(C_{K_v})=2$ if $C(K_v)=\emptyset$; thus a real place is deficient if and only if $g$ is even and $C(K_v)=\emptyset$.\par
At a finite place $v$ with residue field $k_v$, let $\mathcal{C}$ be the minimal regular model of $C_{K_v}$ over $\mathcal{O}_{K_v}$, and write its special fibre as $\mathcal{C}_s=\sum_i d_i C_i$, where the $C_i$ are the irreducible components over $k_v$, $d_i$ is the multiplicity of $C_i$, and $e_i$ is the number of geometric irreducible components of $C_i\times_{k_v}\overline{k}_v$ (equivalently, the degree over $k_v$ of the constant field of the normalisation of $C_i^{\mathrm{red}}$). Then $I(C_{K_v})=\gcd_i(d_i e_i)$ (see [21, \S9.2] and the references therein; cf.\ [3]). 

\section{The integral criteria}

\subsection{Invariance of the obstruction class}

\textbf{Lemma 3.1.} The Poonen--Stoll obstruction class $c_\lambda\in\Sha_{\mathrm{nd}}(A/K)[2]$ is fixed by every $\sigma\in\Aut_K(A,\lambda)$.

\bigskip 
\noindent
\textbf{Proof.} Let $\sigma\in\Aut_K(A,\lambda)$, so that $\sigma^\dagger=\sigma^{-1}$. By the adjoint relation~(2.1), $\sigma$ acts on $\Sha_{\mathrm{nd}}(A/K)[2^\infty]$ as an isometry of $\langle\cdot,\cdot\rangle_\lambda$. Hence for every $x\in\Sha_{\mathrm{nd}}(A/K)[2^\infty]$, \[ \langle x,\sigma c_\lambda\rangle_\lambda =\langle\sigma^\dagger x,c_\lambda\rangle_\lambda =\langle\sigma^{-1}x,c_\lambda\rangle_\lambda =\langle\sigma^{-1}x,\sigma^{-1}x\rangle_\lambda =\langle x,x\rangle_\lambda =\langle x,c_\lambda\rangle_\lambda. \] By non-degeneracy of the Cassels--Tate pairing, $\sigma c_\lambda=c_\lambda$. \textbf{Q.E.D.}

\subsection{The odd-order case}

\textbf{Proof of Theorem~A(1).} Let $G\subset\Aut_K(A,\lambda)$ be a finite subgroup of odd order with $N_G=\sum_{\sigma\in G}\sigma=0$ in $\End_K(A)$. By Lemma~3.1, every $\sigma\in G$ fixes $c_\lambda$, so $N_G(c_\lambda)=|G|c_\lambda$. The assumption $N_G=0$ therefore gives $|G|c_\lambda=0$. Since $|G|$ is odd and $2c_\lambda=0$, it follows that $c_\lambda=0$, which gives $\langle c_\lambda,c_\lambda\rangle_\lambda=0$ and the concluding assertions of Theorem~A by Section~2.1. \textbf{Q.E.D.}

\bigskip 
\noindent
\textbf{Remark 3.2.} The universal order-$2$ subgroup $\{\pm1\}$ has vanishing norm yet does not force $c_\lambda=0$, so the odd-order hypothesis cannot be dropped. When $A$ is $K$-simple and $G\neq\{1\}$, the vanishing $N_G=0$ is automatic: choosing $\sigma\in G\setminus\{1\}$, we have $(\sigma-1)N_G=0$ in the division algebra $\End_K^0(A)$ with $\sigma-1\neq0$, whence $N_G=0$. On the other hand, Theorem~A(1) fails without the vanishing-norm hypothesis $N_G=0$: if $(B,\lambda_B)/K$ satisfies $\langle c_{\lambda_B},c_{\lambda_B}\rangle_{\lambda_B}=\frac12$ and $G=\mathbb{Z}/3\mathbb{Z}$ acts on $(A,\lambda)=(B^3,\lambda_B^3)$ by cyclic permutation of the factors, then $|G|=3$ is odd, $N_G\neq0$, and $c_\lambda=(c_{\lambda_B},c_{\lambda_B},c_{\lambda_B})$ satisfies $\langle c_\lambda,c_\lambda\rangle_\lambda=\frac32\equiv\frac12\pmod{\mathbb{Z}}$, so $c_\lambda\neq0$ and $|\Sha_{\mathrm{nd}}(A/K)[2^\infty]|$ is not even a square.

\subsection{The general integral criterion}

\textbf{Proof of Theorem~A(2).} Let $R_2\subset\End_K(A)\otimes\mathbb{Z}_2$ be a unital $\dagger$-stable $\mathbb{Z}_2$-subalgebra admitting no odd-dimensional $\dagger$-self-dual simple $\mathbb{F}_2$-module. By Section~2.2, $M:=\Sha_{\mathrm{nd}}(A/K)[2^\infty]$ is a finite left $R_2$-module equipped with the $\dagger$-equivariant non-degenerate pairing $\langle\cdot,\cdot\rangle_\lambda$. Lemma~2.1(2) therefore implies that $|M|$ is a square. By Section~2.1, this is equivalent to $\langle c_\lambda,c_\lambda\rangle_\lambda=0$ (i.e., $\delta=0$) and yields the concluding assertions of Theorem~A. \textbf{Q.E.D.}

\bigskip 
\noindent
\textbf{Corollary 3.3.} Suppose $R_2\subset\End_K(A)\otimes\mathbb{Z}_2$ is a unital $\dagger$-stable $\mathbb{Z}_2$-subalgebra that is a maximal order in $R_2\otimes_{\mathbb{Z}_2}\mathbb{Q}_2$. Then $\langle c_\lambda,c_\lambda\rangle_\lambda=0$ (and hence $|\Sha_{\mathrm{nd}}(A/K)[2^\infty]|$ is a square) in each of the following cases: \begin{enumerate} \item $R_2\otimes_{\mathbb{Z}_2}\mathbb{Q}_2\cong F\otimes_{\mathbb{Q}}\mathbb{Q}_2$ for a totally real field $F$ (with $\dagger=\mathrm{id}$) in which every prime above $2$ has even residue degree; \item $R_2\otimes_{\mathbb{Z}_2}\mathbb{Q}_2\cong L\otimes_{\mathbb{Q}}\mathbb{Q}_2$ for a CM field $L$ (with $\dagger$ equal to complex conjugation) in which every $\dagger$-fixed prime above $2$ has even residue degree (in particular, whenever no prime above $2$ is fixed by $\dagger$); \item $R_2\otimes_{\mathbb{Z}_2}\mathbb{Q}_2\cong B\otimes_{\mathbb{Q}}\mathbb{Q}_2$ for a quaternion algebra $B$ over a totally real field $F$. \end{enumerate}

\bigskip 
\noindent
\textbf{Proof.} Write $J(\cdot)$ for the Jacobson radical. In~(1), $R_2/J(R_2)\cong\prod_{\mathfrak{p}\mid2}k_{\mathfrak{p}}$, and each simple $R_2$-module $k_{\mathfrak{p}}$ has even $\mathbb{F}_2$-dimension $[k_{\mathfrak{p}}:\mathbb{F}_2]$. In~(2), the simple modules of $R_2/J(R_2)\cong\prod_{\mathfrak{q}\mid2}k_{\mathfrak{q}}$ are permuted by $(-)^\wedge$ via $\mathfrak{q}\mapsto\mathfrak{q}^\dagger$; hence every $\dagger$-self-dual simple module corresponds to a $\dagger$-fixed prime $\mathfrak{q}=\mathfrak{q}^\dagger$, which has even $\mathbb{F}_2$-dimension by hypothesis. In~(3), since $R_2$ is a maximal order, it contains the primitive central idempotents of $F\otimes_{\mathbb{Q}}\mathbb{Q}_2$, so $R_2\cong\prod_{\mathfrak{p}\mid2}\mathcal{O}_{\mathfrak{p}}$ with each $\mathcal{O}_{\mathfrak{p}}$ a maximal order in $B\otimes_F F_{\mathfrak{p}}$. For each prime $\mathfrak{p}\mid2$ of $F$ with residue degree $f_{\mathfrak{p}}$, the maximal order $\mathcal{O}_{\mathfrak{p}}\subset B\otimes_F F_{\mathfrak{p}}$ satisfies either $\mathcal{O}_{\mathfrak{p}}/J(\mathcal{O}_{\mathfrak{p}})\cong\mathbb{F}_{2^{2f_{\mathfrak{p}}}}$ (if $B$ ramifies at $\mathfrak{p}$) or $\mathcal{O}_{\mathfrak{p}}/J(\mathcal{O}_{\mathfrak{p}})\cong M_2(\mathbb{F}_{2^{f_{\mathfrak{p}}}})$ (if $B$ splits at $\mathfrak{p}$); in either case the unique simple $\mathcal{O}_{\mathfrak{p}}$-module has even $\mathbb{F}_2$-dimension $2f_{\mathfrak{p}}$. Theorem~A(2) therefore applies in all three cases. \textbf{Q.E.D.}

\bigskip 
\noindent
\textbf{Remark 3.4.} The conclusion of Theorem~A(2) is strictly weaker than that of Theorem~A(1), both algebraically at the level of finite $R_2$-modules and arithmetically for general principally polarised abelian varieties. First, let $R_2=\mathbb{Z}_2[\zeta_3]$ with $\dagger=\mathrm{id}$ (whose unique simple module $\mathbb{F}_4$ has even $\mathbb{F}_2$-dimension~$2$; writing $\zeta_3$ also for its image in $\mathbb{F}_4$), and equip $M=\mathbb{F}_4$ with the non-degenerate, antisymmetric, $\dagger$-equivariant pairing \[ \langle x,y\rangle:=\tfrac12\operatorname{Tr}_{\mathbb{F}_4/\mathbb{F}_2}(xy)\in\mathbb{Q}_2/\mathbb{Z}_2. \] Since $x\mapsto x^2$ is the Frobenius automorphism of $\mathbb{F}_4/\mathbb{F}_2$, one has $\langle x,x\rangle=\frac12\operatorname{Tr}_{\mathbb{F}_4/\mathbb{F}_2}(x^2)=\frac12\operatorname{Tr}_{\mathbb{F}_4/\mathbb{F}_2}(x)=\langle x,1\rangle$ for all $x\in\mathbb{F}_4$. Thus the unique obstruction class is $c=1\neq0$ (the pairing is not alternating, since $\langle\zeta_3,\zeta_3\rangle=\frac12\neq0$), even though $\langle c,c\rangle=\frac12\operatorname{Tr}_{\mathbb{F}_4/\mathbb{F}_2}(1)=0$ and $|M|=4$ is a square.\\

An arithmetic realisation is obtained as follows. Let $(B,\lambda_B)/K$ be a principally polarised abelian variety with $c_{\lambda_B}\neq 0$ (for instance, the Jacobian $B=J(C_d)$ of Proposition~3.6 below), and equip $A=B^2$ with the product polarisation $\lambda=\lambda_B^2$. The endomorphism \[ T=\begin{pmatrix}0&1\\1&1\end{pmatrix}\in M_2(\mathbb{Z})\subset\End_K(A) \] is Rosati self-adjoint (since the Rosati involution on $\End_K(B^2)=M_2(\End_K(B))$ acts by $(r_{ij})^\dagger=(r_{ji}^{\dagger_B})$, hence by matrix transpose on $M_2(\mathbb{Z})$) and satisfies $T^2-T-1=0$. Thus $R_2=\mathbb{Z}_2[T]\cong\mathbb{Z}_2\bigl[\frac{1+\sqrt{5}}{2}\bigr]$ is a unital $\dagger$-stable $\mathbb{Z}_2$-subalgebra whose unique simple $\mathbb{F}_2$-module is $\mathbb{F}_4$ (of even $\mathbb{F}_2$-dimension~$2$). Theorem~A(2) therefore applies, so $\langle c_\lambda,c_\lambda\rangle_\lambda=0$. On the other hand, for every $x=(x_1,x_2)\in\Sha_{\mathrm{nd}}(A/K)=\Sha_{\mathrm{nd}}(B/K)^2$ the product pairing gives $\langle x,x\rangle_\lambda=\langle x_1,c_{\lambda_B}\rangle_{\lambda_B}+\langle x_2,c_{\lambda_B}\rangle_{\lambda_B}$, whence $c_\lambda=(c_{\lambda_B},c_{\lambda_B})\neq 0$ (while $\langle c_\lambda,c_\lambda\rangle_\lambda=2\langle c_{\lambda_B},c_{\lambda_B}\rangle_{\lambda_B}=0$).\par
Moreover, when $\langle c_{\lambda_B},c_{\lambda_B}\rangle_{\lambda_B}=\frac12$ (as in Proposition~3.6), the $\mathbb{F}_2$-span of $\{(c_{\lambda_B},0),(0,c_{\lambda_B})\}$ inside $\Sha_{\mathrm{nd}}(A/K)[2]$ is stable under $R_2$ and, identifying $R_2/2R_2=\mathbb{F}_2[\bar{T}]\cong\mathbb{F}_4$ via $\bar{T}\mapsto\zeta_3$, is isometric as a paired $R_2$-module to the abstract $\mathbb{F}_4$-module above (via $c_\lambda\leftrightarrow 1$, $(c_{\lambda_B},0)\leftrightarrow\zeta_3$, $(0,c_{\lambda_B})\leftrightarrow\zeta_3^2$). This shows that the purely module-theoretic distinction is realised arithmetically.\par
For a maximal order $R_2\cong\prod_{\mathfrak{p}_+\mid 2} R_{2,\mathfrak{p}_+}$ in $L\otimes_{\mathbb{Q}}\mathbb{Q}_2$ (as in Corollary~3.3(2), with maximal totally real subfield $L^+=L^\dagger$), any block where $\mathfrak{p}_+$ splits or is unramified in $L/L^+$ admits an element $u$ with $u+u^\dagger=1$ (an orthogonal idempotent in the split case, or via surjectivity of the integral trace in the unramified case), forcing $\langle x,x\rangle=\langle ux,x\rangle+\langle u^\dagger x,x\rangle=\langle ux,x\rangle+\langle x,ux\rangle=0$ on that summand. Only a ramified $\dagger$-fixed prime of even residue degree guarantees square order via Lemma~2.1(2) without forcing strict alternation by a trace-one element. The following example realises a mixed CM threefold combining a split conjugate pair of residue degree~$1$ with such a ramified even-degree prime.

\bigskip 
\noindent
\textbf{Example 3.5.} Let $h(x)=x^3+x^2-5x+2$ and let $\theta$ be a root of $h$. Since $h(\pm 1),h(\pm 2)\neq 0$ and the discriminant $\Delta(h)=229>0$ is prime, $h$ is irreducible over $\mathbb{Q}$ and $L^+=\mathbb{Q}(\theta)$ is a totally real cubic field with ring of integers $\mathcal{O}_{L^+}=\mathbb{Z}[\theta]$. Reducing modulo~$2$ gives $h(x)\equiv x(x^2+x+1)\pmod{2}$, so $(2)\mathcal{O}_{L^+}=\mathfrak{p}_{+,1}\mathfrak{p}_{+,2}$, where $\mathfrak{p}_{+,1}=(2,\theta)$ has residue degree~$1$ and $\mathfrak{p}_{+,2}=(2,\theta^2+\theta+1)$ has residue degree~$2$. \par
Set $\beta:=-5(\theta^2+\theta+1)$ and $L:=L^+(\sqrt{\beta})$. Since $\theta^2+\theta+1>0$ at every real embedding of $L^+$, $\beta$ is totally negative and $L$ is a CM field of degree~$6$.\par
At $\mathfrak{p}_{+,1}$, one has $L^+_{\mathfrak{p}_{+,1}}=\mathbb{Q}_2$; since $h(6)=224\equiv 0\pmod{32}$ and $h'(6)=115\equiv 1\pmod{2}$, Hensel's lemma yields $\theta\equiv 6\pmod{8}$ in $L^+_{\mathfrak{p}_{+,1}}$, whence $\beta\equiv -5(36+6+1)\equiv 1\pmod{8}\in(\mathbb{Q}_2^\times)^2$. Thus $\mathfrak{p}_{+,1}$ splits in $L/L^+$ into a conjugate pair $\mathfrak{q}_1,\mathfrak{q}_1^\dagger$ of residue degree~$1$ (in particular, $\mathfrak{p}_{+,1}$ is unramified in $L/L^+$). \par
On the other hand, $N_{L^+/\mathbb{Q}}(\theta^2+\theta+1)=\operatorname{Res}(h,x^2+x+1)=52=4\cdot 13$; since $\theta\in\mathfrak{p}_{+,1}$ forces $\theta^2+\theta+1\notin\mathfrak{p}_{+,1}$, it follows that $(\theta^2+\theta+1)=\mathfrak{p}_{+,2}\mathfrak{p}_{13}$ for a prime $\mathfrak{p}_{13}$ of norm~$13$. As $5\nmid 229\cdot 52$, the prime $5$ is unramified in $L^+$ and coprime to $(\theta^2+\theta+1)$, so $\beta$ is squarefree in $\mathcal{O}_{L^+}$ with $v_{\mathfrak{p}_{+,2}}(\beta)=1$. Hence $x^2-\beta$ is Eisenstein at $\mathfrak{p}_{+,2}$, so $\mathfrak{p}_{+,2}$ ramifies in $L/L^+$ as $\mathfrak{p}_{+,2}\mathcal{O}_L=\mathfrak{q}_2^2$, where $\mathfrak{q}_2=\mathfrak{q}_2^\dagger$ has residue field $\mathbb{F}_4$, local maximal order $\mathcal{O}_{L_{\mathfrak{q}_2}}=\mathcal{O}_{L^+_{\mathfrak{p}_{+,2}}}[\sqrt{\beta}]$, and local different $(2\sqrt{\beta})=\mathfrak{p}_{+,2}(\sqrt{\beta})\mathcal{O}_{L_{\mathfrak{q}_2}}$. \par
Combining this with the unramified prime $\mathfrak{p}_{+,1}$ and the tamely ramified odd prime divisors of $(\beta)$ gives $\mathfrak{D}_{L/L^+}=\mathfrak{p}_{+,2}(\sqrt{\beta})\mathcal{O}_L$. Moreover, $\theta(\theta^2+\theta-5)=-2$ with $N_{L^+/\mathbb{Q}}(\theta)=-2$ yields $(\theta)=\mathfrak{p}_{+,1}$ and $\mathfrak{p}_{+,2}=(\theta^2+\theta-5)$, while $\mathfrak{D}_{L^+/\mathbb{Q}}=(h'(\theta))$, whence \[ \mathfrak{D}_{L/\mathbb{Q}}=\bigl((\theta^2+\theta-5)h'(\theta)\sqrt{\beta}\bigr)\mathcal{O}_L. \]\par
Put $\xi:=\bigl((\theta^2+\theta-5)h'(\theta)\sqrt{\beta}\bigr)^{-1}$, so that $\xi^\dagger=-\xi$ and $\xi\mathcal{O}_L=\mathfrak{D}_{L/\mathbb{Q}}^{-1}$. Choose a CM type $\Phi=\{\varphi_1,\varphi_2,\varphi_3\}$ extending the three real embeddings of $L^+$ with $\operatorname{Im}\varphi_j(\xi)>0$ for each $j$. On the complex torus $A_{\mathbb{C}}:=\mathbb{C}^3/\Phi(\mathcal{O}_L)$, the alternating form \[ \mathcal{E}(x,y):=\operatorname{Tr}_{L/\mathbb{Q}}(\xi x^\dagger y) \] is integral and unimodular on $\mathcal{O}_L$, is the imaginary part of a positive definite Hermitian form, and satisfies $\mathcal{E}(rx,y)=\mathcal{E}(x,r^\dagger y)$, so the induced principal polarisation $\lambda$ has Rosati involution restricting to complex conjugation on $\mathcal{O}_L$ [2]. The field $L$ contains no imaginary quadratic subfield (otherwise $\beta$ would be a rational integer times a square in $(L^+)^{\times}$, and since $2$ is unramified in $L^+$ the valuations of $\beta$ at $\mathfrak{p}_{+,1}$ and $\mathfrak{p}_{+,2}$ would be congruent modulo~$2$); since $[L:\mathbb{Q}]=6$, $L$ has no proper CM subfield, so $\Phi$ is primitive. Thus $A_{\mathbb{C}}$ is simple [2]. Once $A_{\mathbb{C}}$ is simple, $\End_{\mathbb{C}}^0(A_{\mathbb{C}})$ is a division algebra acting faithfully on the $\mathbb{Q}$-vector space $H_1(A_{\mathbb{C}},\mathbb{Q})\cong\mathbb{Q}^6$, whence $\dim_{\mathbb{Q}}\End_{\mathbb{C}}^0(A_{\mathbb{C}})\mid 6$. As it already contains the degree-$6$ field $L$, we conclude $\End_{\mathbb{C}}^0(A_{\mathbb{C}})=L$, and maximality of $\mathcal{O}_L$ then yields $\End_{\mathbb{C}}(A_{\mathbb{C}})=\mathcal{O}_L$. Furthermore, the group of roots of unity in $L$ is $\mu(L)=\{\pm 1\}$ (since $L$ has no imaginary quadratic subfield it contains neither $\mu_3$ nor $\mu_4$, and no cyclotomic field of degree~$6$ has maximal totally real subfield of discriminant~$229$), so $\Aut_{\mathbb{C}}(A_{\mathbb{C}},\lambda)=\{\pm 1\}$.\par
There are only finitely many $\mathbb{C}$-isomorphism classes of principally polarised abelian threefolds with CM by $\mathcal{O}_L$ [2]. Spreading out the triple $(A_{\mathbb{C}},\lambda,\mathcal{O}_L)$ to an integral finite-type $\overline{\mathbb{Q}}$-scheme $W$, the induced morphism from $W_{\mathbb{C}}$ to the coarse moduli space $\mathcal{A}_{3,\mathbb{C}}$ of principally polarised abelian threefolds is constant (as $W_{\mathbb{C}}$ is connected, $\mathcal{A}_{3,\mathbb{C}}$ is separated and quasi-projective, and only finitely many $\mathbb{C}$-isomorphism classes carry a compatible $\mathcal{O}_L$-action). Taking the fibre at any $w_0\in W(\overline{\mathbb{Q}})$ therefore yields a principally polarised abelian threefold $(A_0,\lambda_0)$ defined over $\overline{\mathbb{Q}}$ whose base change to $\mathbb{C}$ is isomorphic to $(A_{\mathbb{C}},\lambda)$, with $\End_{\overline{\mathbb{Q}}}(A_0)=\mathcal{O}_L$ and $\Aut_{\overline{\mathbb{Q}}}(A_0,\lambda_0)=\{\pm 1\}$. The finite system of defining equations then descends the triple to a number field $K$, producing a $K$-simple principally polarised abelian threefold $(A,\lambda)/K$ with $\End_K(A)=\mathcal{O}_L$, $\Aut_K(A,\lambda)=\{\pm 1\}$, and $R_2:=\End_K(A)\otimes\mathbb{Z}_2\cong\mathcal{O}_L\otimes_{\mathbb{Z}}\mathbb{Z}_2$.\par
The simple $\mathbb{F}_2$-modules of $R_2$ consist of two one-dimensional non-$\dagger$-self-dual modules (from $\mathfrak{q}_1,\mathfrak{q}_1^\dagger$) and one two-dimensional $\dagger$-self-dual module (from $\mathfrak{q}_2$). Moreover, every $u=a+b\sqrt{\beta}\in\mathcal{O}_{L_{\mathfrak{q}_2}}=\mathcal{O}_{L^+_{\mathfrak{p}_{+,2}}}[\sqrt{\beta}]$ satisfies $u+u^\dagger=2a\in 2\mathcal{O}_{L^+_{\mathfrak{p}_{+,2}}}\subset\mathfrak{q}_2\mathcal{O}_{L_{\mathfrak{q}_2}}$, so that block contains no element of trace one. Nevertheless, Theorem~A(2) (equivalently Corollary~3.3(2)) applies and yields $\langle c_\lambda,c_\lambda\rangle_\lambda=0$ and square $|\Sha_{\mathrm{nd}}(A/K)[2^\infty]|$. 

\subsection{An infinite $\mathbb{Q}$-simple family with a rational automorphism
of order $4$}

Let \[ f_0(x):=-7x^6+2x^5+6x^4+6x^2-2x-7. \] For any nonzero squarefree integer $d$, write $C_d$ for the curve $y^2=d\,f_0(x)$. The identity $f_0(-1/x)=x^{-6}f_0(x)$ holds identically in $\mathbb{Q}(x)$. Since $f_0$ is separable of degree $6$ (as verified in the proof of Proposition~3.6 below), $C_d$ is smooth of genus $2$ for every nonzero squarefree integer $d$, and the map \[ \alpha\colon(x,y)\longmapsto\bigl(-1/x,\,y/x^3\bigr) \] is a $\mathbb{Q}$-rational automorphism of $C_d$ of order $4$ satisfying $\alpha^2(x,y)=(x,-y)=\iota$, the hyperelliptic involution. On the principally polarised Jacobian $(J(C_d),\lambda)$, the induced automorphism $\alpha_*\in\Aut_{\mathbb{Q}}(J(C_d),\lambda)$ satisfies $\alpha_*^2=-1$ and $\alpha_*^\dagger=\alpha_*^{-1}=-\alpha_*$ [2]. Hence $G:=\langle\alpha_*\rangle$ has vanishing norm $N_G=1+\alpha_*+\alpha_*^2+\alpha_*^3=0$, and $R_2:=\operatorname{Im}(\mathbb{Z}_2[G])\cong\mathbb{Z}_2[i]\subset\End_{\mathbb{Q}}(J(C_d))\otimes\mathbb{Z}_2$ carries complex conjugation as $\dagger$. Its unique simple $\mathbb{F}_2$-module $\mathbb{Z}_2[i]/(1+i)\cong\mathbb{F}_2$ is one-dimensional and $\dagger$-self-dual.

\bigskip 
\noindent
\textbf{Proposition 3.6.} Let $d\ge 1$ be any squarefree integer all of whose prime divisors satisfy \[ q\equiv 1\pmod{8\cdot 3\cdot 7\cdot 11\cdot 149}. \] Then $C_d$ satisfies: \begin{enumerate} \item $J(C_d)$ is $\mathbb{Q}$-simple, and distinct choices of $d$ yield pairwise non-isogenous Jacobians over $\mathbb{Q}$; \item $C_d$ is deficient solely at the real place $v=\infty$. \end{enumerate} Consequently, $\langle c_\lambda,c_\lambda\rangle_\lambda=\frac12$, $c_\lambda\neq 0$, and $|\Sha_{\mathrm{nd}}(J(C_d)/\mathbb{Q})[2^\infty]|$ is twice a square for every such $d$.

\bigskip 
\noindent
\textbf{Proof.} Observe that $f_0(x)=(x^2+1)B(x)$, where $B(x):=-7x^4+2x^3+13x^2-2x-7$. A direct computation gives $\Delta(x^2+1)=-4$, $\operatorname{Res}(x^2+1,B)=|B(i)|^2=|-27-4i|^2=745=5\cdot 149$, and $\Delta(B)=2^6\cdot 3^2\cdot 5\cdot 149$, so that \[ \Delta(f_0)=-2^8\cdot 3^2\cdot 5^3\cdot 149^3\neq 0. \] Hence $C_d$ is smooth of genus $2$, and $J(C_d)$ has good reduction at every prime $p\nmid 2\cdot 3\cdot 5\cdot 149\cdot d$ (including $p=7$, since $\Delta(f_0)$ is the binary-form discriminant of the homogenised sextic; see below).

\smallskip
\noindent\emph{Proof of~(2).} For $x\neq 0$, writing $u=x-1/x$ yields $f_0(x)=(x^2+1)x^2(-7u^2+2u-1)$. Since $-7u^2+2u-1$ has discriminant $-24<0$ and negative leading coefficient, and $f_0(0)=-7<0$, we have $d\,f_0(x)<0$ for all $x\in\mathbb{R}$ (with leading coefficient $-7d<0$ ruling out real points at infinity). Thus $C_d(\mathbb{R})=\emptyset$, so the real place $v=\infty$ is deficient by Section~2.3.\par
The following local points witness that $C_d(\mathbb{Q}_p)\neq\emptyset$ (hence $I(C_{d,\mathbb{Q}_p})=1$) for every finite prime $p$: \begin{center} \begin{tabular}{ll} \hline Prime $p$ & Local witness for $C_d(\mathbb{Q}_p)\neq\emptyset$ \\ \hline $2$ & $d\in(\mathbb{Q}_2^\times)^2$; $f_0(0)=-7\equiv 1\pmod{8}$ (Hensel lift on $C_1$) \\ $3$ & $d\in(\mathbb{Q}_3^\times)^2$; $f_0(1)=-2\equiv 1\pmod{3}$ (Hensel lift on $C_1$) \\ $5$ & $f_0(-2)=-395\equiv 0$, $f_0'(-2)\equiv 1\pmod{5}$; root $x_0\in\mathbb{Z}_5$ gives $(x_0,0)$ \\ $7$ & $d\in(\mathbb{Q}_7^\times)^2$; $f_0(-2)=-395\equiv 2^2\pmod{7}$ (Hensel lift on $C_1$) \\ $11$ & $d\in(\mathbb{Q}_{11}^\times)^2$; $f_0(0)=-7\equiv 2^2\pmod{11}$ (Hensel lift on $C_1$) \\ $13$ & $5^2+1\equiv 0\pmod{13}$; Hensel root $x_0\in\mathbb{Z}_{13}$ of $x^2+1$ gives $(x_0,0)$ \\ $149$ & $d\in(\mathbb{Q}_{149}^\times)^2$; $f_0(0)=-7\equiv 69^2\pmod{149}$ (Hensel lift on $C_1$) \\ $q\mid d$ & $q\equiv 1\pmod{4}$; root $x_0\in\mathbb{Z}_q$ of $x^2+1$ gives $(x_0,0)$ \\ $p\ge 17$, $p\nmid 149d$ & good reduction; $\#C_d(\mathbb{F}_p)\ge p+1-4\sqrt{p}>0$, lifts by Hensel \\ \hline \end{tabular} \end{center} Thus $v=\infty$ is the unique deficient place of $C_d$.

\smallskip 
\noindent\emph{Proof of~(1).} Since $d\equiv 1\pmod{7}$, $C_d$ has good reduction at $p=7$: although the leading coefficient of $f_0$ is $-7$, the coefficient of $x^5$ is $2\not\equiv 0\pmod{7}$, so the homogenised sextic remains separable modulo $7$ with a simple root at infinity. Thus the special fibre is given in the weighted projective model by the affine equation $y^2=x(x^2+1)(2x^2-x-2)$ (with separable right-hand side of degree $5$), and its unique point at infinity is a Weierstrass point. Evaluating at all points of $\mathbb{P}^1(\mathbb{F}_7)$ yields: $y^2=0$ at $x=0,\infty$; $y^2\equiv 4$ (square) at $x=4,5$; $y^2\equiv 5$ (non-square) at $x=1,2,3,6$. Hence $\#C_d(\mathbb{F}_7)=6$ and the Frobenius trace is $a_7=8-6=2$.\par
Over $\mathbb{F}_{49}$, the four base points $x=1,2,3,6\in\mathbb{P}^1(\mathbb{F}_7)$ at which $f_0$ is a non-square become squares, contributing an additional $8$ points and hence $6+8=14$ points above $\mathbb{P}^1(\mathbb{F}_7)$. The Klein four-group $V_4=\langle\mathrm{Frob}_7,\alpha_0\rangle$ (with $\alpha_0(x)=-1/x$) acts on the remaining $42$ points of $\mathbb{P}^1(\mathbb{F}_{49})\setminus\mathbb{P}^1(\mathbb{F}_7)$, preserving the vanishing of $f_0(x)$ and, where non-zero, its square class in $\mathbb{F}_{49}^\times$. The $2$ points fixed by $\alpha_0$ are the roots of $x^2+1=0$ (contributing $2$ points); the $8$ points fixed by $\mathrm{Frob}_7\circ\alpha_0$ (the roots of $x^8=-1$) comprise the $2$ roots of $2x^2-x-2=0$ (contributing $2$ points) together with $3$ conjugate pairs under $\mathrm{Frob}_7$ (each contributing $0$ or $4$ points, since all six roots of the homogeneous sextic have now been accounted for); and the remaining $32$ points form $8$ free $V_4$-orbits (each contributing $0$ or $8$ points). Therefore \[ \#C_d(\mathbb{F}_{49})\equiv 14+2+2\equiv 2\pmod{4}. \] Suppose for contradiction that $J(C_d)$ were not $\mathbb{Q}$-simple, so $J(C_d)\sim_{\mathbb{Q}}E_1\times E_2$ for elliptic curves $E_1,E_2/\mathbb{Q}$. Since no elliptic curve over $\mathbb{Q}$ admits a $\mathbb{Q}$-rational endomorphism of square $-1$, the presence of $\alpha_*$ forces $E_1\sim_{\mathbb{Q}}E_2$, hence $J(C_d)\sim_{\mathbb{Q}}E_1^2$. By the N\'eron--Ogg--Shafarevich criterion the elliptic curve $E_1$ also has good reduction at $p=7$. At the good prime $p=7$ the characteristic polynomial of Frobenius would then be $(T^2-aT+7)^2$ with $2a=a_7=2$, i.e., $(T^2-T+7)^2$, giving $\#C_d(\mathbb{F}_{49})=49+1-2(1^2-14)=76\equiv 0\pmod{4}$, a contradiction. Thus $J(C_d)$ is $\mathbb{Q}$-simple.\par
Finally, at any odd prime $q\mid d$, the congruence on $q$ implies $q\nmid 2\cdot 3\cdot 5\cdot 149$, so $J(C_1)$ has good reduction at $q$. Writing $\chi_d$ for the quadratic character associated to $\mathbb{Q}(\sqrt{d})/\mathbb{Q}$, we have $T_\ell(J(C_d))\cong T_\ell(J(C_1))\otimes\chi_d$ for every prime $\ell\neq q$. By the N\'eron--Ogg--Shafarevich criterion [3, Ch.~7], inertia at $q$ acts trivially on $T_\ell(J(C_1))$; since $q\mid d$ is odd and $d$ is squarefree, $\chi_d$ is ramified at $q$, so inertia at $q$ acts non-trivially on $T_\ell(J(C_d))$ and $J(C_d)$ therefore has bad reduction at $q$. Consequently, the set of bad primes of $J(C_d)$ outside $\{2,3,5,149\}$ is precisely the set of prime divisors of $d$. Since isogenous abelian varieties over $\mathbb{Q}$ share the same primes of bad reduction, distinct squarefree $d$ yield pairwise non-isogenous Jacobians, and Dirichlet's theorem on primes in arithmetic progressions [14,20] guarantees infinitely many such $d$. The final assertions follow from Section~2.1. \textbf{Q.E.D.}

\bigskip 
\noindent
\textbf{Remark 3.7.} Although $J(C_d)$ is $\mathbb{Q}$-simple, it splits geometrically. Over $\overline{\mathbb{Q}}$, let $\mu=(-27+\sqrt{745})/4$ and $k=\mu-1/\mu=-27/2$. The involution $\eta(x)=(\mu x+1)/(x-\mu)$ interchanges $i$ and $-i$, and induces $u\mapsto (ku+4)/(u-k)$ on $u=x-1/x$, which interchanges the two roots of $-7u^2+2u-1=0$ and thus preserves the root set of $f_0$. In the relation $(x-\mu)^6 f_0(\eta(x))=\gamma f_0(x)$, setting $x=0$ and using $f_0(-1/\mu)=\mu^{-6}f_0(\mu)$ yields $\gamma=-f_0(\mu)/7>0$ (since $\mu\in\mathbb{R}$ and $f_0<0$ on $\mathbb{R}$); applying $\eta$ twice and using $\eta(x)-\mu=(\mu^2+1)/(x-\mu)$ then gives $\gamma^2=(\mu^2+1)^6$, so $\gamma=(\mu^2+1)^3$. The lift \[ \tilde{\eta}(x,y)=\bigl(\eta(x),\,(\mu^2+1)^{3/2}(x-\mu)^{-3}y\bigr) \] satisfies $\tilde{\eta}^2=\mathrm{id}$ and $\tilde{\eta}\neq\iota$. Since the hyperelliptic involution on a genus-$2$ curve is unique, $\tilde{\eta}\neq\iota$ yields a genus-$1$ quotient, so $J(C_d)$ splits geometrically. 

\section{The rational criterion and applications}

\subsection{Proof of Theorem B }

\textbf{Proof of Theorem~B.} We first verify the exact identity \begin{equation} \tag{4.1} s_2(A/K)=r_{2^\infty}(A/K)+\dim_{\mathbb{F}_2}\Sha_{\mathrm{nd}}(A/K)[2] \end{equation} stated in the Introduction (cf.\ [17, proof of Theorem~10.20]). Let $r:=\operatorname{rk}_{\mathbb{Z}}A(K)$ be the Mordell--Weil rank. Since $A(K)\cong\mathbb{Z}^r\oplus A(K)_{\mathrm{tors}}$ with $A(K)_{\mathrm{tors}}$ finite, we have \[ \dim_{\mathbb{F}_2}\bigl(A(K)/2A(K)\bigr) =r+\dim_{\mathbb{F}_2}\bigl(A(K)_{\mathrm{tors}}/2A(K)_{\mathrm{tors}}\bigr) =r+\dim_{\mathbb{F}_2}A(K)[2]. \] From the Kummer short exact sequence \[ 0\longrightarrow A(K)/2A(K)\longrightarrow \Sel_2(A/K)\longrightarrow \Sha(A/K)[2]\longrightarrow 0 \] it follows that \[ s_2(A/K)=\dim_{\mathbb{F}_2}\Sel_2(A/K)-\dim_{\mathbb{F}_2}A(K)[2] =r+\dim_{\mathbb{F}_2}\Sha(A/K)[2]. \] By Section~2.1, the divisible subgroup $D:=\Sha(A/K)[2^\infty]_{\mathrm{div}}$ is isomorphic to $(\mathbb{Q}_2/\mathbb{Z}_2)^t$ for some integer $t\ge 0$. Since $D$ is injective, we have a splitting $\Sha(A/K)[2^\infty]\cong(\mathbb{Q}_2/\mathbb{Z}_2)^t\oplus\Sha_{\mathrm{nd}}(A/K)[2^\infty]$ with $\Sha_{\mathrm{nd}}(A/K)[2^\infty]$ finite, and taking $2$-torsion gives $\dim_{\mathbb{F}_2}\Sha(A/K)[2]=t+\dim_{\mathbb{F}_2}\Sha_{\mathrm{nd}}(A/K)[2]$. Likewise, in the direct limit of the $2^n$-Kummer sequences, \[ 0\longrightarrow A(K)\otimes_{\mathbb{Z}}\mathbb{Q}_2/\mathbb{Z}_2 \longrightarrow \Sel_{2^\infty}(A/K) \longrightarrow \Sha(A/K)[2^\infty]\longrightarrow 0, \] the left-hand term is $(\mathbb{Q}_2/\mathbb{Z}_2)^r$ (hence injective), so the sequence splits as abelian groups, yielding $\Sel_{2^\infty}(A/K)\cong(\mathbb{Q}_2/\mathbb{Z}_2)^{r+t}\oplus\Sha_{\mathrm{nd}}(A/K)[2^\infty]$. Taking Pontryagin duals gives $X:=\operatorname{Hom}_{\mathbb{Z}_2}(\Sel_{2^\infty}(A/K),\mathbb{Q}_2/\mathbb{Z}_2)\cong\mathbb{Z}_2^{r+t}\oplus\Sha_{\mathrm{nd}}(A/K)[2^\infty]^\wedge$, so $X$ is a finitely generated $\mathbb{Z}_2$-module of $\mathbb{Z}_2$-rank $r_{2^\infty}(A/K)=r+t$. Combining the above equalities establishes~(4.1). By the structure theorem of Section~2.1, $\Sha_{\mathrm{nd}}(A/K)[2^\infty]\cong H\oplus H\oplus(\mathbb{Z}/2\mathbb{Z})^\delta$, whence \[ \dim_{\mathbb{F}_2}\Sha_{\mathrm{nd}}(A/K)[2]=2\dim_{\mathbb{F}_2}H[2]+\delta\equiv\delta\pmod{2}. \] Substituting this into~(4.1) establishes $s_2(A/K)\equiv r_{2^\infty}(A/K)+\delta\pmod{2}$.\par
Now let $R_2\subset\End_K(A)\otimes\mathbb{Z}_2$ be a unital $\dagger$-stable $\mathbb{Z}_2$-subalgebra such that every simple $(R_2\otimes_{\mathbb{Z}_2}\mathbb{Q}_2)$-module has even $\mathbb{Q}_2$-dimension. For each $n\ge 1$, the action of $\End_K(A)\otimes\mathbb{Z}_2$ on $A[2^n]$ commutes with $\operatorname{Gal}(\overline{K}/K)$ and preserves local Kummer conditions, so $\Sel_{2^\infty}(A/K)$ is a left $R_2$-module. Hence its Pontryagin dual $X$ is equipped with the left $R_2$-action $(a\cdot f)(x):=f(a^\dagger x)$ for $a\in R_2$. Extending scalars to $\mathbb{Q}_2$, the space $V:=X\otimes_{\mathbb{Z}_2}\mathbb{Q}_2$ becomes a finite-dimensional left $(R_2\otimes_{\mathbb{Z}_2}\mathbb{Q}_2)$-module of $\mathbb{Q}_2$-dimension $r_{2^\infty}(A/K)$. By the Jordan--H\"older theorem for the finite-dimensional $\mathbb{Q}_2$-algebra $R_2\otimes_{\mathbb{Z}_2}\mathbb{Q}_2$, $\dim_{\mathbb{Q}_2}V$ is the sum of the $\mathbb{Q}_2$-dimensions of its simple composition factors and is therefore even. Thus $r_{2^\infty}(A/K)\equiv 0\pmod{2}$, reducing the congruence to $s_2(A/K)\equiv\delta\pmod{2}$.\par
Under the above hypothesis on $R_2$, we have $\delta=1$ if and only if $s_2(A/K)$ is odd (in which case $R_2$ admits an odd-dimensional $\dagger$-self-dual simple $\mathbb{F}_2$-module by the contrapositive of Theorem~A(2)). When $(A,\lambda)$ is the Jacobian of a curve $C/K$, Section~2.1 shows that $\delta$ agrees with the parity of the number of deficient places of $C$, and hence so does $s_2(J(C)/K)$. \textbf{Q.E.D.}\\

In particular, for the family $C_d/\mathbb{Q}$ of Proposition~3.6, the algebra $R_2=\mathbb{Z}_2[i]$ satisfies $R_2\otimes_{\mathbb{Z}_2}\mathbb{Q}_2\cong\mathbb{Q}_2(i)$, whose unique simple module has even $\mathbb{Q}_2$-dimension $2$, so that $r_{2^\infty}(J(C_d)/\mathbb{Q})$ is even; combined with the unique deficient place at infinity (forcing $\delta=1$), this yields that $s_2(J(C_d)/\mathbb{Q})$ is odd.

\bigskip 
\noindent
\textbf{Corollary 4.1.} Let $(A,\lambda)/K$ be a principally polarised abelian variety over a number field, and let $R_2\subset\End_K(A)\otimes\mathbb{Z}_2$ be a unital $\dagger$-stable $\mathbb{Z}_2$-subalgebra such that every simple $\mathbb{F}_2$-module of $R_2$ has even $\mathbb{F}_2$-dimension. Then $\delta=0$, and both $r_{2^\infty}(A/K)$ and $s_2(A/K)$ are even.

\bigskip 
\noindent
\textbf{Proof.} Theorem~A(2) gives $\delta=0$. Moreover, with $X:=\operatorname{Hom}_{\mathbb{Z}_2}(\Sel_{2^\infty}(A/K),\mathbb{Q}_2/\mathbb{Z}_2)$ as in the proof of Theorem~B, the torsion subgroup $X_{\mathrm{tors}}$ is $R_2$-stable, so the torsion-free quotient $\Lambda:=X/X_{\mathrm{tors}}$ is a free $\mathbb{Z}_2$-module of rank $r_{2^\infty}(A/K)$ carrying a left $R_2$-action. Since $2$ lies in the centre of $R_2$, $2\Lambda$ is an $R_2$-submodule, and hence $\Lambda/2\Lambda$ is a finite left $R_2$-module of $\mathbb{F}_2$-dimension $r_{2^\infty}(A/K)$; by the Jordan--H\"older theorem, this dimension is the sum of the $\mathbb{F}_2$-dimensions of its simple composition factors and is therefore even. By~(4.1) and the proof of Theorem~B, $s_2(A/K)\equiv r_{2^\infty}(A/K)+\delta\equiv 0\pmod{2}$. \textbf{Q.E.D.}

\bigskip 
\noindent
\textbf{Remark 4.2.} In Theorem~B, the deduction that $r_{2^\infty}(A/K)$ is even does not require $\dagger$-stability of $R_2$: without $\dagger$, the Pontryagin dual $X$ is naturally a right $R_2$-module (via $(f\cdot a)(x):=f(ax)$), and since $\mathbb{Q}_2$-linear duality gives a dimension-preserving bijection between simple left and simple right $(R_2\otimes_{\mathbb{Z}_2}\mathbb{Q}_2)$-modules, the $\mathbb{Q}_2$-dimensions of the simple modules of $R_2\otimes_{\mathbb{Z}_2}\mathbb{Q}_2$ and of its opposite algebra coincide. Rosati stability is used only for the integral duality criterion of Theorem~A(2) and the resulting deduction of an odd-dimensional $\dagger$-self-dual simple $\mathbb{F}_2$-module in Theorem~B. 

\subsection{Odd-order cyclic covers of smooth conics}

\textbf{Proposition 4.3.} Let $p$ be an odd prime, let $K$ be a number field containing $\mu_p$, and let $Q\subset\mathbb{P}^2_K$ be a smooth conic. Choose two distinct $K$-rational lines $L_1,L_2\subset\mathbb{P}^2_K$ meeting $Q$ transversely in disjoint divisors $D_1,D_2$ of degree~$2$, defined by linear forms $\ell_1,\ell_2$. Let $\pi\colon C\to Q$ be the smooth projective model of the cyclic cover of degree~$p$ defined by $y^p=\ell_1/\ell_2$, and write $\lambda$ for the canonical principal polarisation on $J(C)$. Then: \begin{enumerate} \item $C$ is a smooth projective geometrically integral curve of even genus $g=p-1\ge 2$, and the scaling action $(P,y)\mapsto(P,\zeta y)$ ($\zeta\in\mu_p$) induces a subgroup $G\subset\Aut_K(J(C),\lambda)$ of order~$p$ with vanishing norm $N_G=0$ in $\End_K(J(C))$; \item a place $v$ of $K$ is deficient for $C$ if and only if $Q(K_v)=\emptyset$. \end{enumerate} In particular, $c_\lambda=0$ by Theorem~A(1), and the number of places $v$ of $K$ with $Q(K_v)=\emptyset$ is even (in agreement with Hilbert reciprocity [20,26]), while any prescribed finite even set of finite places of $K$ can be realised as the exact deficient locus.

\bigskip 
\noindent
\textbf{Proof.} Such lines $L_1,L_2$ exist over any infinite field $K$: pick $O\in\mathbb{P}^2(K)\setminus Q(K)$; at most two lines through $O$ are tangent to $Q$, so any other two $K$-rational lines through $O$ intersect $Q$ transversely in disjoint degree-$2$ divisors $D_1,D_2$.

\smallskip 
\noindent\emph{Proof of~(1).} The divisor $\operatorname{div}(\ell_1/\ell_2)=D_1-D_2$ is reduced and supported on $4$ geometric points, so $\ell_1/\ell_2$ is not a $p$-th power in $\overline{K}(Q)$, and the smooth projective model $C$ is geometrically integral. The map $\pi$ is totally ramified of index~$p$ over the $4$ points of $\operatorname{Supp}(D_1+D_2)$ and \'etale elsewhere. By Riemann--Hurwitz, \[ 2g-2=p(2\cdot 0-2)+4(p-1)=2p-4, \] so $g=p-1$ is even and $g-1=p-2$ is odd. Since $\mu_p\subset K^\times$, the group $G\cong\mu_p$ acts $K$-rationally on $C$ and hence preserves the principal polarisation $\lambda$ on $J(C)$ [2]. Since the quotient $C/G\cong Q$ has genus~$0$, the Albanese map $\pi_*\colon J(C)\to J(Q)=0$ vanishes, whence $N_G=\pi^*\circ\pi_*=0$ in $\End_K(J(C))$. Since $g=p-1\ge 2$, a generator of $G$ cannot act trivially on $J(C)$ (else $N_G=p\neq 0$), so $G$ embeds into $\Aut_K(J(C),\lambda)$ as a subgroup of order~$p$.

\smallskip 
\noindent\emph{Proof of~(2).} Let $\widetilde{D}_1:=(\pi^*D_1)_{\mathrm{red}}$ be the reduced preimage of $D_1$. Because $\pi^*D_1=p\widetilde{D}_1$ is $K$-rational and $\pi$ is totally ramified over $D_1$, the divisor $\widetilde{D}_1$ is $K$-rational of degree~$2$. Hence $I(C_{K_v})\mid 2$ for every place $v$ of $K$.\par
If $Q(K_v)=\emptyset$, every $K_v$-rational divisor on $Q$ has even degree (by Riemann--Roch, since $Q$ has genus $0$). For any $K_v$-rational divisor $E$ on $C$, the pushforward $\pi_*(E)$ is a $K_v$-rational divisor on $Q$ of degree $\deg(E)$, so $\deg(E)$ is even. Thus $I(C_{K_v})=2$. Since $g-1=p-2$ is odd, $I(C_{K_v})\nmid(g-1)$, so $v$ is deficient by Section~2.3.\par
If instead $Q(K_v)\neq\emptyset$, choose $P_0\in Q(K_v)$; then $\pi^*(P_0)$ is a $K_v$-rational divisor on $C$ of degree~$p$. Together with $\widetilde{D}_1$ of degree~$2$, this gives $I(C_{K_v})\mid\gcd(p,2)=1$, so $I(C_{K_v})=1\mid(g-1)$ and $v$ is non-deficient.
The final statement follows from Theorem~A(1) together with the classification of quaternion algebras over $K$ [20,26]. Note that $K$ is totally imaginary since $\mu_p\subset K$, so no archimedean place can be deficient. \textbf{Q.E.D.}

\bigskip 
\noindent
\textbf{Remark 4.4.} By contrast, superelliptic curves $C\colon y^p=f(x)$ over $\mathbb{P}^1_K$ ($p$ an odd prime, $f\in K[x]$ separable of degree $n\ge3$) are always trivially non-deficient at every place $v$ of $K$: if $p\nmid n$, the unique point above $\infty\in\mathbb{P}^1$ is $K$-rational, giving $I(C_{K_v})=1$; if $p\mid n$, say $n=pk$, Riemann--Hurwitz gives $g-1=p\cdot\frac{k(p-1)-2}{2}$, where $m:=\frac{k(p-1)-2}{2}\in\mathbb{Z}$ since $p$ is odd, so the pullback of $m[\infty]$ along the cover $C\to\mathbb{P}^1_K$ is a $K$-rational divisor of degree $g-1$. Replacing $\mathbb{P}^1$ by a non-split conic $Q$ is therefore essential to produce non-trivial local defects in Theorem~A(1). 

\subsection{Local defects and $2$-Selmer parity under quadratic twists}

Let $\chi\colon\operatorname{Gal}(\overline{K}/K)\to\{\pm1\}$ be a quadratic character, and let $A^\chi/K$ be the quadratic twist of $A$ by $\chi$, equipped with a $\overline{K}$-isomorphism $\phi\colon A_{\overline{K}}\xrightarrow{\sim} A^\chi_{\overline{K}}$ satisfying $\phi^{-1}\circ\tau(\phi)=\chi(\tau)\in\{\pm1\}$ for all $\tau\in\operatorname{Gal}(\overline{K}/K)$. For $d\in K^\times$, write $\chi_d$ for the quadratic character corresponding to the extension $K(\sqrt{d})/K$, and set $A^{(d)}:=A^{\chi_d}$.

\bigskip 
\noindent
\textbf{Proposition 4.5.} Let $(A,\lambda)/K$ be a principally polarised abelian variety and let $\chi$ be a quadratic character of $K$. \begin{enumerate} \item The polarisation $\lambda$ induces a $K$-rational principal polarisation $\lambda^\chi$ on $A^\chi$, the conjugation $r\mapsto \phi\circ r\circ\phi^{-1}$ induces an isomorphism of rings with involution $(\End_K(A),\dagger)\xrightarrow{\sim}(\End_K(A^\chi),\dagger^\chi)$, and $\phi$ restricts to a $\operatorname{Gal}(\overline{K}/K)$-module isomorphism $A[2]\xrightarrow{\sim}A^\chi[2]$. \item If $(A,\lambda)$ satisfies the hypotheses of Theorem~A(1) or Theorem~A(2), then so does $(A^\chi,\lambda^\chi)$, and in particular $\delta(A^\chi)=\delta(A)=0$ for every $\chi$ (writing $\delta(A)$ for the invariant $\delta$ attached to $(A,\lambda)$). \item If there exists a unital $\dagger$-stable $\mathbb{Z}_2$-subalgebra $R_2\subset\End_K(A)\otimes\mathbb{Z}_2$ such that every simple $(R_2\otimes_{\mathbb{Z}_2}\mathbb{Q}_2)$-module has even $\mathbb{Q}_2$-dimension, then \begin{equation} \tag{4.2} \dim_{\mathbb{F}_2}\Sel_2(A^\chi/K)-\dim_{\mathbb{F}_2}\Sel_2(A/K) \equiv \delta(A^\chi)-\delta(A)\pmod{2}. \end{equation} When $(A,\lambda)$ is the canonically polarised Jacobian of a geometrically hyperelliptic curve $C/K$ of genus $g\ge 2$ (whose unique hyperelliptic involution $\iota$ is $K$-rational and induces $[-1]$ on $J(C)$), let $C^\chi$ be the quadratic twist of $C$ by $\chi$ via $\iota$ (writing $C^{(d)}:=C^{\chi_d}$ when $\chi=\chi_d$), so that $(J(C)^\chi,\lambda^\chi)$ is isomorphic to the canonically polarised Jacobian $(J(C^\chi),\lambda_{C^\chi})$. Then \begin{equation} \tag{4.3} \dim_{\mathbb{F}_2}\Sel_2(J(C)^\chi/K)-\dim_{\mathbb{F}_2}\Sel_2(J(C)/K) \equiv \sum_{v\in S(C,\chi)} 2\bigl(\varepsilon_v(\lambda^\chi)-\varepsilon_v(\lambda)\bigr)\pmod{2}, \end{equation} where $S(C,\chi)$ consists of the places $v$ of $K$ at which $\chi_v\neq1$ and either $v\mid2\infty$, the curve $C$ has bad reduction at $v$, or $\chi_v$ is ramified; moreover, $\varepsilon_v(\lambda^\chi)=\varepsilon_v(\lambda)$ for every $v\notin S(C,\chi)$. \end{enumerate}

\bigskip 
\noindent
\textbf{Proof.} Since $[-1]\in\Aut_K(A,\lambda)$ is central in $\End_K(A)$ and satisfies $[-1]^\vee\circ\lambda\circ[-1]=\lambda$, both $\lambda^\chi:=(\phi^\vee)^{-1}\circ\lambda\circ\phi^{-1}$ and $r^\chi:=\phi\circ r\circ\phi^{-1}$ (for $r\in\End_K(A)$) are fixed by $\operatorname{Gal}(\overline{K}/K)$. Direct computation gives $(r^\chi)^{\dagger^\chi}=(r^\dagger)^\chi$, and since $-1$ acts trivially on $A[2]$, $\phi|_{A[2]}$ is $\operatorname{Gal}(\overline{K}/K)$-equivariant. This proves~(1).\par
Part~(2) is immediate from~(1) and Theorem~A. For~(3), part~(1) gives $\dim_{\mathbb{F}_2}A^\chi(K)[2]=\dim_{\mathbb{F}_2}A(K)[2]$ and transports $R_2$ to a unital $\dagger^\chi$-stable subalgebra of $\End_K(A^\chi)\otimes\mathbb{Z}_2$ with the same simple modules over $\mathbb{Q}_2$. Applying Theorem~B to both $(A,\lambda)$ and $(A^\chi,\lambda^\chi)$ and taking the difference yields~(4.2).\par
It remains to verify the Jacobian specialisation for a geometrically hyperelliptic curve $C/K$ of genus $g\ge 2$. Since $(J(C)^\chi,\lambda^\chi)\cong(J(C^\chi),\lambda_{C^\chi})$, we have $\delta(J(C)^\chi)\equiv\sum_v 2\varepsilon_v(\lambda^\chi)\pmod{2}$ and $\delta(J(C))\equiv\sum_v 2\varepsilon_v(\lambda)\pmod{2}$ by Section~2.1. If $v\notin S(C,\chi)$, then either $\chi_v=1$ (so $C^\chi_{K_v}\cong C_{K_v}$ and hence $\varepsilon_v(\lambda^\chi)=\varepsilon_v(\lambda)$) or $v\nmid2\infty$, $C$ has good reduction at $v$, and $\chi_v$ is unramified. In the latter case the minimal regular model $\mathcal{C}/\mathcal{O}_{K_v}$ is the unique smooth proper model [3], so $\iota$ extends uniquely to an $\mathcal{O}_{K_v}$-automorphism of $\mathcal{C}$ by canonicity. Since $\mathcal{C}$ is projective over $\mathcal{O}_{K_v}$ and $\iota$ preserves the ample canonical sheaf $\omega_{\mathcal{C}/\mathcal{O}_{K_v}}$, the unramified quadratic twist descends via \'etale descent to a smooth proper (hence minimal regular) geometrically integral model $\mathcal{C}^\chi/\mathcal{O}_{K_v}$ of $C^\chi_{K_v}$; its special fibre is geometrically integral of multiplicity~$1$, whence $I(C^\chi_{K_v})=1=I(C_{K_v})$ and $\varepsilon_v(\lambda^\chi)=0=\varepsilon_v(\lambda)$ by Section~2.3. \textbf{Q.E.D.}\\

Under the hypothesis of Proposition~4.5(3), for $g=1$ one always has $\delta(J(C))=\delta(J(C)^\chi)=0$, so~(4.2) already gives $\dim_{\mathbb{F}_2}\Sel_2(J(C)^\chi/K)\equiv\dim_{\mathbb{F}_2}\Sel_2(J(C)/K)\pmod{2}$. 

\section{Explicit examples and comparisons}

\subsection{Quadratic twists of the genus-$2$ family and a $2$-inert RM benchmark}

\textbf{Proposition 5.1.} Recall from Section~3.4 the curves $C_d\colon y^2=d\,f_0(x)$ for squarefree integers $d\neq 0$ (so that $C_d=C_1^{(d)}$ in the notation of Proposition~4.5(3), and $C_1$ is deficient solely at $v=\infty$ by Proposition~3.6(2)). Put $N_0:=8\cdot 3\cdot 7\cdot 11\cdot 149$. \begin{enumerate} \item Let $q$ be any prime with $q\equiv -79^{-1}\pmod{N_0}$, and set $d^*:=-79q$. Then the quadratic twist $C_{d^*}$ has a $\mathbb{Q}$-simple Jacobian, is non-deficient at every place of $\mathbb{Q}$, and satisfies \[ \dim_{\mathbb{F}_2}\Sel_2(J(C_{d^*})/\mathbb{Q})-\dim_{\mathbb{F}_2}\Sel_2(J(C_1)/\mathbb{Q})\equiv 1\pmod{2}. \] \item Let $q$ be any prime with $q\equiv -1\pmod{N_0}$, and set $d':=-q$. Then $C_{d'}$ has a $\mathbb{Q}$-simple Jacobian, is deficient solely at the finite prime $v=q$, and satisfies $s_2(J(C_{d'})/\mathbb{Q})\equiv 1\pmod{2}$, non-square $|\Sha_{\mathrm{nd}}(J(C_{d'})/\mathbb{Q})[2^\infty]|$, and \[ \dim_{\mathbb{F}_2}\Sel_2(J(C_{d'})/\mathbb{Q})\equiv\dim_{\mathbb{F}_2}\Sel_2(J(C_1)/\mathbb{Q})\pmod{2}. \] \end{enumerate} By Dirichlet's theorem [14,20], each case yields infinitely many pairwise non-isogenous $\mathbb{Q}$-simple Jacobians.

\bigskip 
\noindent
\textbf{Proof.} In both cases the twisting parameter satisfies $d^*\equiv d'\equiv 1\pmod{N_0}$. In particular, $d^*,d'\equiv 1\pmod{7}$, so the reduction modulo $7$ coincides with that of $C_1$, and the mod-$7$ argument of Proposition~3.6(1) shows that $J(C_{d^*})$ and $J(C_{d'})$ are $\mathbb{Q}$-simple. In case~(1), since $79\equiv -1\pmod{8}$, the congruence on $q$ implies $q\equiv 1\pmod{8}$ (in particular $q\equiv 1\pmod{4}$), which excludes $q\in\{2,3,5,7,11,13,79,149\}$ (none of which is congruent to $1$ modulo $8$); in case~(2), the congruence $q\equiv -1\pmod{N_0}$ forces $q\ge N_0-1>149$, so again $q\notin\{2,3,5,7,11,13,79,149\}$. Thus $q$ is the unique prime of bad reduction outside $\{2,3,5,79,149\}$, and the Jacobians are pairwise non-isogenous as $q$ varies (as in Proposition~3.6(1)).\par
By Proposition~4.5(3), for any quadratic character $\chi$ of $\mathbb{Q}$ one has $\varepsilon_v(\lambda^\chi)=\varepsilon_v(\lambda)$ for every place $v\notin S(C_1,\chi)$. Since $d^*\equiv d'\equiv 1\pmod{N_0}$ implies $d^*,d'\in(\mathbb{Q}_p^\times)^2$ for $p\in\{2,3,149\}$, and since $C_1$ has good reduction outside $\{2,3,5,149\}$ and is non-deficient at every finite prime (Proposition~3.6(2)), we have $S(C_1,\chi_{d^*})\subseteq\{\infty,5,79,q\}$ and $S(C_1,\chi_{d'})\subseteq\{\infty,5,q\}$ (with $v=5$ included if and only if $\bigl(\frac{d^*}{5}\bigr)=-1$, respectively $\bigl(\frac{d'}{5}\bigr)=-1$). Every place outside these candidate sets is therefore immediately non-deficient.\par
The local indices $I(C_{d^*,\mathbb{Q}_v})$ and $I(C_{d',\mathbb{Q}_v})$ and witnesses on the candidate sets $S(C_1,\chi_{d^*})$ and $S(C_1,\chi_{d'})$ are summarised below (with $B(x)=-7x^4+2x^3+13x^2-2x-7$ as in the proof of Proposition~3.6): \begin{center} \begin{tabular}{p{1.0cm}p{5.5cm}p{5.5cm}} \hline Place $v$ & $C_{d^*}$ ($d^*=-79q$): index and witness & $C_{d'}$ ($d'=-q$): index and witness \\ \hline $\infty$ & $I=1$: $d^*f_0(0)=553q>0$, real point $(0,\sqrt{553q})$ & $I=1$: $d'f_0(0)=7q>0$, real point $(0,\sqrt{7q})$ \\ $5$ & $I=1$: $f_0(-2)\equiv 0$, $f_0'(-2)\equiv 1\pmod{5}$, Hensel root $(x_0,0)$ & $I=1$: $f_0(-2)\equiv 0$, $f_0'(-2)\equiv 1\pmod{5}$, Hensel root $(x_0,0)$ \\ $79$ & $I=1$: $B(-2)\equiv 0\pmod{79}$, simple root lifts to $(x_0,0)$ & $I=1$: $79\notin S(C_1,\chi_{d'})$ \\ $q$ & $I=1$: $q\equiv 1\pmod{4}$, root of $x^2+1$ gives $(x_0,0)$ & $I=2$: deficient (proved below) \\ \hline \end{tabular} \end{center}

\smallskip \noindent\emph{Proof of~(1).} At $p=q$, $x^2+1$ has a root $x_0\in\mathbb{Z}_q$, giving $(x_0,0)\in C_{d^*}(\mathbb{Q}_q)$. At $p=79$, we have $B(-2)=-79\equiv 0\pmod{79}$; since $79\nmid\Delta(f_0)=-2^8\cdot 3^2\cdot 5^3\cdot 149^3$, $-2$ is a simple root of $f_0$ modulo $79$ and lifts by Hensel's lemma to a root $x_0\in\mathbb{Z}_{79}$, giving $(x_0,0)\in C_{d^*}(\mathbb{Q}_{79})$. Thus $C_{d^*}$ has no deficient places. Since $C_1$ has a single deficient place and $R_2=\mathbb{Z}_2[i]$ satisfies the hypothesis of Theorem~B, Proposition~4.5(3) and~(4.3) give the stated $2$-Selmer parity flip.

\smallskip \noindent\emph{Proof of~(2).} Since $q\equiv -1\pmod{N_0}$, we have $q\equiv 7\pmod{8}$ (hence $q\equiv 3\pmod{4}$) and $q\equiv 2\pmod{3}$. It remains only to show that $v=q$ is deficient for $C_{d'}$. Let $L/\mathbb{Q}_q$ be any finite extension of odd degree $m=ef$, where $e=e(L/\mathbb{Q}_q)$ and $f=[k_L:\mathbb{F}_q]$ are both odd, and suppose for contradiction that $P\in C_{d'}(L)$. If $P$ lies at infinity, putting $X=1/x$ and $Y=y/x^3$ gives $Y^2=-q(-7+2X+\cdots)$ with $X=0$, which is impossible since $v_L(7q)=e$ is odd. Thus $P=(x,y)$ is affine. If $v_L(x)<0$, then $v_L(-qf_0(x))=e+6v_L(x)$ is odd, again impossible. Hence $x\in\mathcal{O}_L$, and the equation $y^2=-qf_0(x)$ forces $v_L(f_0(x))>0$ (either $y=0$, or $2v_L(y)=e+v_L(f_0(x))$ with $e$ odd), so the reduction $\bar{x}\in k_L$ is a root of $f_0(x)=(x^2+1)B(x)$ in $k_L$. Since $q\equiv 3\pmod{4}$, $x^2+1$ is irreducible of degree $2$ over $\mathbb{F}_q$ and has no root in the odd-degree extension $k_L/\mathbb{F}_q$. Therefore $B(\bar{x})=0$ with $\bar{x}\neq 0$ (as $B(0)=-7\not\equiv 0\pmod{q}$), so $\bar{u}:=\bar{x}-\bar{x}^{-1}\in k_L$ satisfies $-7\bar{u}^2+2\bar{u}-1=0$. However, the discriminant of $-7u^2+2u-1$ is $-24$, and since $q\equiv 7\pmod{8}$ and $q\equiv 2\pmod{3}$ quadratic reciprocity gives \[ \left(\frac{-24}{q}\right) =\left(\frac{-1}{q}\right)\left(\frac{2}{q}\right)^3\left(\frac{3}{q}\right) =(-1)\cdot 1\cdot\left(-\left(\frac{q}{3}\right)\right)=-1. \] Hence $-7u^2+2u-1$ is also irreducible of degree $2$ over $\mathbb{F}_q$ and has no root in $k_L$, a contradiction. Thus $C_{d'}(L)=\emptyset$ for every odd-degree extension $L/\mathbb{Q}_q$, whence $I(C_{d',\mathbb{Q}_q})=2$ (as $I(C_{d',\mathbb{Q}_q})\mid 2g-2=2$) and $v=q$ is deficient by Section~2.3. Theorem~B and Proposition~4.5(3) now yield all remaining assertions. \textbf{Q.E.D.}

\bigskip 
\noindent
\textbf{Proposition 5.2.} Let $(A,\lambda)=(J_0(23),\lambda)/\mathbb{Q}$ be the canonically polarised Jacobian of the genus-$2$ modular curve $X_0(23)/\mathbb{Q}$, and let $\iota$ be the unique hyperelliptic involution of $X_0(23)$ (which induces $[-1]$ on $A$). For every quadratic character $\chi$ of $\mathbb{Q}$, let $X_0(23)^\chi$ denote the quadratic twist of $X_0(23)$ by $\chi$ via $\iota$, so that $(A^\chi,\lambda^\chi)$ is the canonically polarised Jacobian of $X_0(23)^\chi$. Then: \begin{enumerate} \item $\Aut_{\mathbb{Q}}(A^\chi,\lambda^\chi)=\{\pm 1\}$; \item $\langle c_{\lambda^\chi},c_{\lambda^\chi}\rangle_{\lambda^\chi}=0$, $|\Sha_{\mathrm{nd}}(A^\chi/\mathbb{Q})[2^\infty]|$ is a square, and the number of deficient places of $X_0(23)^\chi$ is even; \item $r_{2^\infty}(A^\chi/\mathbb{Q})$ is even, and $s_2(A^\chi/\mathbb{Q})\equiv 0\pmod{2}$. \end{enumerate}

\bigskip 
\noindent
\textbf{Proof.} The curve $X_0(23)/\mathbb{Q}$ has genus $2$ and good reduction outside $23$, and $S_2(\Gamma_0(23))$ is spanned by a Galois-conjugate pair of weight-$2$ newforms with Fourier coefficients $a_2=(-1\pm\sqrt{5})/2$ [25]. Accordingly, the Hecke operator $T_2\in\End_{\mathbb{Q}}(A)$ is induced by the symmetric Hecke correspondence on $X_0(23)$ (so that $2\nmid 23$ guarantees Rosati self-adjointness $T_2^\dagger=T_2$) and satisfies $T_2^2+T_2-1=0$.\par
Because $A$ has good reduction at $2$, reduction modulo $2$ embeds $\End_{\mathbb{Q}}^0(A)$ into $\End_{\mathbb{F}_2}^0(A_{\mathbb{F}_2})$. Every $\mathbb{F}_2$-endomorphism commutes with the Frobenius endomorphism $\mathrm{Frob}_2$ and hence with $\mathrm{Frob}_2+V_2$ (where $V_2$ denotes the Verschiebung, which satisfies $V_2=2\,\mathrm{Frob}_2^{-1}$ in $\End_{\mathbb{F}_2}^0(A_{\mathbb{F}_2})$), which coincides with the reduction of $T_2$ by the Eichler--Shimura relation [8,23]. Thus every $\psi\in\End_{\mathbb{Q}}^0(A)$ commutes with $T_2$. Since $\End_{\mathbb{Q}}^0(A)$ acts faithfully on the $2$-dimensional $\mathbb{Q}$-vector space $\operatorname{Lie}(A)$ and the minimal polynomial $x^2+x-1$ of $T_2$ is irreducible over $\mathbb{Q}$, the centraliser of $T_2$ in $\End_{\mathbb{Q}}(\operatorname{Lie}(A))\cong M_2(\mathbb{Q})$ is precisely $\mathbb{Q}[T_2]\cong\mathbb{Q}(\sqrt{5})$. Therefore $\End_{\mathbb{Q}}^0(A)=\mathbb{Q}(\sqrt{5})$ with $\dagger=\mathrm{id}$. Any $\sigma\in\Aut_{\mathbb{Q}}(A,\lambda)$ satisfies $\sigma=\sigma^\dagger=\sigma^{-1}$, so $\sigma^2=1$ and hence $\Aut_{\mathbb{Q}}(A,\lambda)=\{\pm 1\}$. By Proposition~4.5(1), the same holds for every twist $(A^\chi,\lambda^\chi)$, proving~(1).\par
The unital $\dagger$-stable $\mathbb{Z}_2$-subalgebra $R_2:=\mathbb{Z}_2[T_2]\cong\mathbb{Z}_2[\frac{1+\sqrt{5}}{2}]$ is the maximal order in $\mathbb{Q}_2(\sqrt{5})$, where $2$ is inert with residue degree $2$. Hence Corollary~3.3(1) and Proposition~4.5(2) yield~(2) for every $\chi$. Finally, since $R_2\otimes_{\mathbb{Z}_2}\mathbb{Q}_2\cong\mathbb{Q}_2(\sqrt{5})$ is a field whose unique simple module has even $\mathbb{Q}_2$-dimension $2$, Theorem~B together with~(2) (or directly Corollary~4.1) yields that $r_{2^\infty}(A^\chi/\mathbb{Q})$ is even and $s_2(A^\chi/\mathbb{Q})\equiv 0\pmod{2}$. \textbf{Q.E.D.}\\

The evenness of $\dim_{\mathbb{F}_2}\Sel_2(A^\chi/\mathbb{Q})$, $\dim_{\mathbb{F}_2}A^\chi(\mathbb{Q})[2]$, and hence $s_2(A^\chi/\mathbb{Q})$ already follows from the fact that both groups are modules over $R_2/2R_2\cong\mathbb{F}_4$; the square order of $|\Sha_{\mathrm{nd}}(A^\chi/\mathbb{Q})[2^\infty]|$, the evenness of the number of deficient places of $X_0(23)^\chi$, and the evenness of $r_{2^\infty}(A^\chi/\mathbb{Q})$ do not follow from this $\mathbb{F}_4$-linearity alone. 

\subsection{Triviality of Morgan's parity map and exact density of the mismatch}

For a principally polarised abelian variety $(A,\lambda)/K$, consider the parity map \[ \epsilon_A\colon\operatorname{Gal}(K(A[2])/K)\longrightarrow\{\pm1\},\qquad \tau\longmapsto(-1)^{\dim_{\mathbb{F}_2}A[2]^\tau}, \] which governs the distribution of $2$-Selmer and $\Sha_{\mathrm{nd}}[2]$ parities in [17, Theorems~1.1 and~10.27].

\bigskip 
\noindent
\textbf{Lemma 5.3.} Let $(A,\lambda)/K$ be a principally polarised abelian variety. If there exists a unital $\dagger$-stable $\mathbb{Z}_2$-subalgebra $R_2\subset\End_K(A)\otimes\mathbb{Z}_2$ admitting no odd-dimensional $\dagger$-self-dual simple $\mathbb{F}_2$-module, then $\epsilon_A(\tau)=1$ for every $\tau\in\operatorname{Gal}(K(A[2])/K)$ (in particular, $\epsilon_A$ is the trivial homomorphism).

\bigskip 
\noindent
\textbf{Proof.} Since elements of $\End_K(A)$ are defined over $K$, the action of $\operatorname{Gal}(\overline{K}/K)$ on the finite $2$-torsion module $A[2]$ commutes with $R_2$. Fix $\tau\in\operatorname{Gal}(\overline{K}/K)$ and set $f:=\tau-1\in\operatorname{End}_{R_2}(A[2])$. From the exact sequence of finite left $R_2$-modules \[ 0\longrightarrow\ker f\longrightarrow A[2]\xrightarrow{\;f\;}A[2]\longrightarrow\operatorname{coker}f\longrightarrow 0, \] additivity of Jordan--H\"older multiplicities gives $[\ker f:S]=[\operatorname{coker}f:S]$ for every finite simple left $R_2$-module $S$.\par
Identifying $\mu_2$ with $\frac12\mathbb{Z}/\mathbb{Z}\subset\mathbb{Q}_2/\mathbb{Z}_2$, the Weil pairing $e_\lambda\colon A[2]\times A[2]\to\mathbb{Q}_2/\mathbb{Z}_2$ induced by $\lambda$ is non-degenerate, $\dagger$-equivariant, and $\operatorname{Gal}(\overline{K}/K)$-invariant (as $\operatorname{Gal}(\overline{K}/K)$ acts trivially on $\mu_2$). Hence the map $\Phi\colon A[2]\xrightarrow{\sim}A[2]^\wedge$, $y\mapsto e_\lambda(\cdot,y)$, is an isomorphism of left $R_2$-modules satisfying \[ \bigl(f^\wedge(\Phi(y))\bigr)(x)=e_\lambda(\tau x-x,y)=e_\lambda(x,\tau^{-1}y-y)=\Phi\bigl((\tau^{-1}-1)y\bigr)(x) \] for all $x,y\in A[2]$, so $f^\wedge\circ\Phi=\Phi\circ(\tau^{-1}-1)$. \par
Because $A[2]$ has exponent $2$, we have $\tau^{-1}-1=(\tau-1)\circ\tau^{-1}=f\circ\tau^{-1}$ with $\tau^{-1}\in\operatorname{Aut}_{R_2}(A[2])$, whence $\operatorname{im}(\tau^{-1}-1)=\operatorname{im}f$ and $\operatorname{coker}(f^\wedge)\cong\operatorname{coker}(\tau^{-1}-1)=\operatorname{coker}f$. Dualising $0\to\ker f\to A[2]\xrightarrow{f}A[2]$ via the contravariant exact functor $(-)^\wedge$ yields $(\ker f)^\wedge\cong\operatorname{coker}(f^\wedge)\cong\operatorname{coker}f$. Consequently, \[ [A[2]^\tau:S]=[\ker f:S]=[\operatorname{coker}f:S]=[(\ker f)^\wedge:S]=[A[2]^\tau:S^\wedge] \] for every finite simple left $R_2$-module $S$. By Lemma~2.1(1), $|A[2]^\tau|$ is a square, i.e., $\dim_{\mathbb{F}_2}A[2]^\tau$ is even and $\epsilon_A(\tau)=1$. \textbf{Q.E.D.}\\

By Lemma~5.3, the integral hypothesis of Theorem~A(2) rules out the non-homomorphism regime of [17, Theorems~1.1(ii) and~10.27(i)]. Recall that in [17, Theorems~1.1(i), 1.2, and~10.27(ii)], each of the three disparity invariants takes values in $[-1,1]$ and determines the proportion of twists $\chi\in\mathcal{C}(K,X)$ (for sufficiently large $X$) whose corresponding invariant ($\dim_{\mathbb{F}_2}\Sel_2$, $r_{2^\infty}$, or $\dim_{\mathbb{F}_2}\Sha_{\mathrm{nd}}[2]$) is even via $\frac12\bigl(1+(-1)^{n(A)}c\bigr)$, where $n(A)$ is the invariant for $A$ and $c$ is the disparity invariant; in particular, $c=+1$ precisely when all twists in $\mathcal{C}(K,X)$ share the parity of $A$. If $R_2$ also satisfies the hypothesis of Theorem~B (for instance, for $J_0(23)$ in Proposition~5.2), then Theorem~B and Proposition~4.5(1)--(3) ensure that for every quadratic character $\chi$ of $K$, both $r_{2^\infty}(A^\chi/K)$ and $\dim_{\mathbb{F}_2}\Sha_{\mathrm{nd}}(A^\chi/K)[2]$ are even while $\dim_{\mathbb{F}_2}\Sel_2(A^\chi/K)\equiv\dim_{\mathbb{F}_2}\Sel_2(A/K)\pmod{2}$; hence all three disparity invariants equal $+1$ without any local computation.\par
By contrast, when the integral hypothesis of Theorem~A(2) fails while Theorem~B remains in force, the parity mismatch can occur with exact density one half in the full quadratic-twist family. Following [17, \S1 and Definition~7.1], for $X>0$ write \[ \mathcal{C}(\mathbb{Q},X):=\bigl\{\chi\in\operatorname{Hom}_{\mathrm{cnts}}(\operatorname{Gal}(\overline{\mathbb{Q}}/\mathbb{Q}),\{\pm1\}):\chi\text{ is unramified at all primes }p\ge X\bigr\} \] for the finite group of quadratic characters of $\mathbb{Q}$ ramified only at primes smaller than $X$.

\bigskip 
\noindent
\textbf{Proposition 5.4.} Let $C_1\colon y^2=f_0(x)$ be the genus-$2$ curve of Section~3.4, and let $J:=J(C_1)/\mathbb{Q}$. Then: \begin{enumerate} \item $\operatorname{Gal}(\mathbb{Q}(J[2])/\mathbb{Q})\cong C_2\times D_8$, and the parity map $\epsilon_J$ is not a homomorphism; \item for all sufficiently large $X>0$, every $\chi\in\mathcal{C}(\mathbb{Q},X)$ has even $2^\infty$-Selmer corank $r_{2^\infty}(J^\chi/\mathbb{Q})$ (so the invariant $\kappa$ of [17, Theorem~1.2] equals $+1$), whereas precisely half of the characters $\chi\in\mathcal{C}(\mathbb{Q},X)$ satisfy simultaneously \[ r_{2^\infty}(J^\chi/\mathbb{Q})\text{ even},\qquad s_2(J^\chi/\mathbb{Q})\text{ odd},\qquad |\Sha_{\mathrm{nd}}(J^\chi/\mathbb{Q})[2^\infty]|\text{ non-square},\qquad \Sha(J^\chi/\mathbb{Q})[2]\neq 0. \] \end{enumerate}

\bigskip 
\noindent
\textbf{Proof.} \emph{Proof of~(1).} Recall from the proof of Proposition~3.6 that $f_0(x)=(x^2+1)B(x)$, where $B(x)=-7x^4+2x^3+13x^2-2x-7$, and that $u=x-x^{-1}$ maps the roots of $B$ onto the roots $u_1,u_2=(1\mp\sqrt{-6})/7$ of $-7u^2+2u-1$ (with splitting field $F:=\mathbb{Q}(\sqrt{-6})$). For each root $u_j$, the preimages under $x\mapsto x-x^{-1}$ satisfy $x^2-u_j x-1=0$, whose discriminant $\Delta_j:=u_j^2+4=(191\mp 2\sqrt{-6})/49$ has norm \[ \Delta_1\Delta_2=N_{F/\mathbb{Q}}(\Delta_1)=\frac{191^2+24}{49^2}=\frac{745}{49}=5\cdot 149\cdot 7^{-2}. \] The splitting field of $B$ over $\mathbb{Q}$ is therefore $K_B=F(\sqrt{\Delta_1},\sqrt{\Delta_2})=F(\sqrt{\Delta_1},\sqrt{745})$. Because $745$ and $-6\cdot 745=-4470$ are non-squares in $\mathbb{Q}^\times$, we have $745\notin(F^\times)^2$; likewise, $N_{F/\mathbb{Q}}(\Delta_1)=745/49$ and $N_{F/\mathbb{Q}}(745\Delta_1)=745^3/49$ are non-squares in $\mathbb{Q}^\times$, so $\Delta_1,745\Delta_1\notin(F^\times)^2$. Hence $[K_B:F]=4$ and $[K_B:\mathbb{Q}]=8$. In particular, for any root $x_1$ of $x^2-u_1x-1$ we have $F=\mathbb{Q}(u_1)\subset\mathbb{Q}(x_1)$ and $[\mathbb{Q}(x_1):F]=2$, so $B$ is irreducible over $\mathbb{Q}$; as $\operatorname{Gal}(K_B/\mathbb{Q})$ acts faithfully and transitively on the four roots of $B$ and has order $8$, it is isomorphic to $D_8$. Since $D_8^{\mathrm{ab}}\cong C_2\times C_2$, the field $K_B$ has precisely three quadratic subfields, namely $\mathbb{Q}(\sqrt{-6})$, $\mathbb{Q}(\sqrt{745})$, and $\mathbb{Q}(\sqrt{-4470})$. None of these equals $\mathbb{Q}(i)$, so $K_B\cap\mathbb{Q}(i)=\mathbb{Q}$, the splitting field of $f_0$ is $K_B(i)$, and \[ \operatorname{Gal}(\mathbb{Q}(J[2])/\mathbb{Q})\cong\operatorname{Gal}(f_0/\mathbb{Q})\cong\operatorname{Gal}(\mathbb{Q}(i)/\mathbb{Q})\times\operatorname{Gal}(K_B/\mathbb{Q})\cong C_2\times D_8 \] (cf.\ [17, Example~10.17]).\par
Label the roots of $x^2+1$ as $\{1,2\}$ and the roots of $B$ as $\{3,4,5,6\}$, identifying $J[2]$ with $V_{\mathrm{even}}/\mathbb{F}_2\mathbf{1}$, where $V_{\mathrm{even}}:=\{v\in\mathbb{F}_2^6:\sum_{j=1}^6 v_j=0\}$ and $\mathbf{1}:=(1,\dots,1)$. Let $\tau_1\in\operatorname{Gal}(K_B(i)/K_B)$ be the transposition $(12)$, and let $\tau_2\in\operatorname{Gal}(K_B(i)/\mathbb{Q}(i))\cong D_8$ be a $4$-cycle $(3456)$ (every subgroup of $S_4$ isomorphic to $D_8$ contains a $4$-cycle). For $\tau_1$ or $\tau_2$, the existence of a fixed root prevents $\tau_j(v)-v$ from equalling $\mathbf{1}$, so $[v]\in J[2]^{\tau_j}$ if and only if $\tau_j(v)=v$, yielding $\dim_{\mathbb{F}_2}J[2]^{\tau_1}=4-1=3$ and $\dim_{\mathbb{F}_2}J[2]^{\tau_2}=2-1=1$. For $\tau_1\tau_2=(12)(3456)$, any $v\in\mathbb{F}_2^6$ with $(\tau_1\tau_2)(v)-v=\mathbf{1}$ alternates on both cycles and hence has odd coordinate sum $1+2=3$, so $v\notin V_{\mathrm{even}}$; thus again $[v]\in J[2]^{\tau_1\tau_2}$ if and only if $(\tau_1\tau_2)(v)=v$, giving $\dim_{\mathbb{F}_2}J[2]^{\tau_1\tau_2}=2-1=1$. Therefore \[ \epsilon_J(\tau_1)=\epsilon_J(\tau_2)=\epsilon_J(\tau_1\tau_2)=-1\neq\epsilon_J(\tau_1)\epsilon_J(\tau_2), \] so $\epsilon_J$ fails to be a homomorphism.

\smallskip \noindent\emph{Proof of~(2).} By Section~4.1, $R_2=\mathbb{Z}_2[i]\subset\End_{\mathbb{Q}}(J)\otimes\mathbb{Z}_2$ satisfies the hypothesis of Theorem~B (as noted in Section~4.1), so by Proposition~4.5(1) and Theorem~B every quadratic twist $J^\chi/\mathbb{Q}$ has even $2^\infty$-Selmer corank $r_{2^\infty}(J^\chi/\mathbb{Q})$ and satisfies $s_2(J^\chi/\mathbb{Q})\equiv\delta(J^\chi)\pmod{2}$. In particular, the proportion in [17, Theorem~1.2] equals $1$, forcing $\kappa=+1$.\par
Moreover, the $\tau_2$-invariance computation above shows that $J(\mathbb{Q})[2]=J[2]^{\operatorname{Gal}(K_B(i)/\mathbb{Q})}$ is $1$-dimensional, generated by $[(1,1,0,0,0,0)]$ (which is fixed by the full group $C_2\times D_8$); by Proposition~4.5(1), $\dim_{\mathbb{F}_2}J^\chi(\mathbb{Q})[2]=1$ for every $\chi$. Thus $s_2(J^\chi/\mathbb{Q})=\dim_{\mathbb{F}_2}\Sel_2(J^\chi/\mathbb{Q})-1$ is odd if and only if $\dim_{\mathbb{F}_2}\Sel_2(J^\chi/\mathbb{Q})$ is even. Since $\epsilon_J$ is not a homomorphism, [17, Theorem~1.1(ii)] implies that for all sufficiently large $X>0$, precisely half of the characters $\chi\in\mathcal{C}(\mathbb{Q},X)$ have $\dim_{\mathbb{F}_2}\Sel_2(J^\chi/\mathbb{Q})$ even, hence $s_2(J^\chi/\mathbb{Q})$ odd. By Theorem~B and Section~2.1, these are precisely the twists with $\delta(J^\chi)=1$, i.e., non-square $|\Sha_{\mathrm{nd}}(J^\chi/\mathbb{Q})[2^\infty]|$ (in particular $\Sha(J^\chi/\mathbb{Q})[2]\neq 0$, in agreement with [17, Theorem~10.27(i)]). \textbf{Q.E.D.} 

\subsection{Comparison with Selmer parity results}

In the quadratic twist framework of Morgan [17, Theorems~1.4, 10.12, and~10.20] (see also Section~5.2), where deficiency accounts for the gap between finite-level and $2^\infty$-Selmer parities, Theorem~B eliminates the corank term, aligning the global mod-$2$ sum of local twist discrepancies with the deficiency change~(4.3) (illustrated by the parity flip in Proposition~5.1 and the trivial change in Proposition~5.2). Bell [1, Theorem~1 and Remark~12] establishes rational corank parity criteria for abelian varieties admitting a $K$-defined endomorphism field with non-trivial Rosati involution (in particular for CM), via a duality argument that handles split conjugate components whose local dimensions need not be even individually; thus even $r_{2^\infty}$ for the $\mathbb{Q}(i)$-action on $J(C_d)$ follows from [1], while combining this with $\delta=1$ from Proposition~3.6 via Theorem~B produces odd $s_2(J(C_d)/\mathbb{Q})$. Conversely, Theorem~B applies directly to real multiplication with trivial Rosati involution (as for $J_0(23)^\chi$) and to non-commutative quaternion algebras, both outside the non-trivial-Rosati framework of [1]. On the mixed CM threefold of Example~3.5, split conjugate factors are handled at the rational level by [1], while Theorem~A(2) controls the integral square class.\par
Among recent preprints, Shu [24, Proposition~6.1(2) and Theorem~6.2(2)] obtains strict alternation and a doubled decomposition of $\Sha_{\mathrm{nd}}(A/K)[2^\infty]$ as an $\mathcal{O}_0$-module (where $\mathcal{O}_0:=\mathcal{O}^\dagger$) for a $\dagger$-stable order $\mathcal{O}$ in a number field with $2\nmid\operatorname{disc}(\mathcal{O})$, under one of three additional hypotheses: non-trivial action of $\dagger$ on $\mathcal{O}$; trivial $\dagger$ together with complete splitting of $2$ in a totally real endomorphism field of degree $\dim A$; or the assumption that $\lambda$ is induced by a $K$-rational line bundle. Thus Proposition~4.3 overlaps with the non-trivial involution case, whereas three regimes treated here lie outside those hypotheses: orders with $2\mid\operatorname{disc}(\mathcal{O})$ (including multiplication by $2$-ramified CM fields as in Example~3.5 and Propositions~3.6 and~5.1, as well as orders non-maximal at $2$); $2$-inert real multiplication without assuming a $K$-rational line bundle inducing the polarisation (as for the twists $J_0(23)^\chi$ of Proposition~5.2); and non-commutative quaternion multiplication (Corollary~3.3(3)). The preprints [15,18] develop complementary frameworks for $G$-covers of not-necessarily-geometrically-connected curves and functorial Cassels--Tate pairings on Galois modules; rational Selmer self-duality arguments as in [10, Theorem~2.1] and [15, Theorem~5.7] operate by a different mechanism from our even-dimension criterion and do not by themselves yield integral square-order conclusions. 

\section{Further directions}

Passing from principal polarisations to arbitrary polarisations $\lambda\colon A\to A^\vee$---and to general $\ell$-primary\\
components---leads to studying how the kernel of $\lambda$ interacts with unital $\dagger$-stable $\mathbb{Z}_\ell$-subalgebras $R_\ell\subset\End_K(A)\otimes\mathbb{Z}_\ell$ (for the Rosati involution on $\End_K^0(A)\otimes\mathbb{Q}_\ell$) at primes $\ell\mid\deg\lambda$, and what constraints this imposes on $|\Sha_{\mathrm{nd}}(A/K)[\ell^\infty]|$ modulo squares [16,21]. An analogous representation-theoretic framework applies to self-dual higher-weight motives via the generalised Cassels--Tate pairing of Flach [13] and the cohomological Poonen--Stoll obstruction of Morgan--Smith [18, Theorem~1.7]. In another direction, combining the field-change formalism of Morgan--Smith [19] with equivariant parity and Birch--Swinnerton-Dyer methods [4,11,12] points towards a joint equivariant refinement for the action of $\operatorname{Gal}(F/K)$ (for a non-abelian Galois extension $F/K$) together with a CM endomorphism ring, particularly at primes splitting in the CM field.\par
Finally, in the setting of Remark~3.4, it remains open whether there exists a $K$-simple (or geometrically simple) principally polarised abelian variety, or a canonically polarised Jacobian, satisfying the hypothesis of Theorem~A(2) with $c_\lambda\neq 0$. It would also be interesting to determine whether the exact density of one half for the parity mismatch established in Proposition~5.4 in the ramification ordering persists when the quadratic twists $C_d$ are ordered by $|d|\le X$. 

\section*{Declarations}

\subsection*{AI Declaration}

During the preparation of this manuscript, the author used AI to assist
with language polishing. All mathematical content, theorems, proofs,
and scientific conclusions were conceived and verified by the author.
The author takes full responsibility for the accuracy and integrity
of the work.

\subsection*{Funding}

This research received no specific grant from any funding agency in
the public, commercial, or not-for-profit sectors.

\subsection*{Conflict of Interest}

The author declares that he has no financial or non-financial conflicts
of interest that could have influenced the research or the preparation
of the manuscript.

\subsection*{Data Availability}

The findings of this study are based on theoretical results and mathematical
proofs presented within the article. No external data or code were
used in this research.

\subsection*{Ethics approval }

This article does not contain any studies with human participants
or animals performed by the author.

\subsection*{Consent for publication}

Not applicable.

\subsection*{Consent to participate}

Not applicable.

\subsection*{Code Availability}

Not applicable.


\begin{thebibliography}{26}

\bibitem{Bell2024}
J. Bell, \emph{$p^\infty$-Selmer ranks of CM abelian varieties}, Bull. Lond. Math. Soc. \textbf{56} (2024), no. 8, 2711--2717.

\bibitem{BirkenhakeLange2004}
C. Birkenhake and H. Lange, \emph{Complex abelian varieties}, 2nd augmented ed., Grundlehren der Mathematischen Wissenschaften, vol. 302, Springer, Berlin, 2004.

\bibitem{BoschLuetkebohmertRaynaud1990}
S. Bosch, W. L\"utkebohmert, and M. Raynaud, \emph{N\'eron models}, Ergebnisse der Mathematik und ihrer Grenzgebiete. 3. Folge, vol. 21, Springer, Berlin, 1990.

\bibitem{BurnsMaciasCastillo2024}
D. Burns and D. Macias Castillo, \emph{On refined conjectures of Birch and Swinnerton-Dyer type for Hasse--Weil--Artin $L$-series}, Mem. Amer. Math. Soc. \textbf{297} (2024), no. 1482.

\bibitem{Cassels1962}
J. W. S. Cassels, \emph{Arithmetic on curves of genus 1. IV: Proof of the Hauptvermutung}, J. Reine Angew. Math. \textbf{211} (1962), 95--112.

\bibitem{Cesnavicius2018}
K. \v{C}esnavi\v{c}ius, \emph{The $\ell$-parity conjecture over the constant quadratic extension}, Math. Proc. Cambridge Philos. Soc. \textbf{165} (2018), no. 3, 385--409.

\bibitem{Chetty2016}
S. Chetty, \emph{Arithmetic local constants for abelian varieties with extra endomorphisms}, Funct. Approx. Comment. Math. \textbf{55} (2016), no. 1, 59--81.

\bibitem{DiamondShurman2005}
F. Diamond and J. Shurman, \emph{A first course in modular forms}, Graduate Texts in Mathematics, vol. 228, Springer, New York, 2005.

\bibitem{DokchitserDokchitser2009}
T. Dokchitser and V. Dokchitser, \emph{Regulator constants and the parity conjecture}, Invent. Math. \textbf{178} (2009), no. 1, 23--71.

\bibitem{DokchitserDokchitser2009sd}
T. Dokchitser and V. Dokchitser, \emph{Self-duality of Selmer groups}, Math. Proc. Cambridge Philos. Soc. \textbf{146} (2009), no. 2, 257--267.

\bibitem{DokchitserDokchitser2010}
T. Dokchitser and V. Dokchitser, \emph{On the Birch--Swinnerton-Dyer quotients modulo squares}, Ann. of Math. (2) \textbf{172} (2010), no. 1, 567--596.

\bibitem{DGKM2025}
V. Dokchitser, H. Green, A. Konstantinou, and A. Morgan, \emph{Parity of ranks of Jacobians of curves}, Proc. Lond. Math. Soc. (3) \textbf{131} (2025), no. 3, Paper No. e70083, 50 pp.

\bibitem{Flach1990}
M. Flach, \emph{A generalisation of the Cassels--Tate pairing}, J. Reine Angew. Math. \textbf{412} (1990), 113--127.

\bibitem{IwaniecKowalski2004}
H. Iwaniec and E. Kowalski, \emph{Analytic number theory}, AMS Colloquium Publications, vol. 53, American Mathematical Society, Providence, RI, 2004.

\bibitem{KonstantinouMorgan2024}
A. Konstantinou and A. Morgan, \emph{On Galois covers of curves and arithmetic of Jacobians}, preprint, arXiv:2407.18258 [math.NT] (2024).

\bibitem{Milne2006}
J. S. Milne, \emph{Arithmetic duality theorems}, 2nd ed., BookSurge, LLC, Charleston, SC, 2006.

\bibitem{Morgan2019}
A. Morgan, \emph{Quadratic twists of abelian varieties and disparity in Selmer ranks}, Algebra Number Theory \textbf{13} (2019), no. 4, 839--899.

\bibitem{MorganSmith2023}
A. Morgan and A. Smith, \emph{The Cassels--Tate pairing for finite Galois modules}, preprint, arXiv:2103.08530 [math.NT] (2023).

\bibitem{MorganSmith2024}
A. Morgan and A. Smith, \emph{Field change for the Cassels--Tate pairing and applications to class groups}, Res. Number Theory \textbf{10} (2024), no. 3, Paper No. 61, 46 pp.

\bibitem{Neukirch2007}
J. Neukirch, \emph{Algebraische Zahlentheorie}, reprint of the 1992 original, Springer, Berlin, 2007.

\bibitem{PoonenStoll1999}
B. Poonen and M. Stoll, \emph{The Cassels--Tate pairing on polarized abelian varieties}, Ann. of Math. (2) \textbf{150} (1999), no. 3, 1109--1149.

\bibitem{Serre1977}
J.-P. Serre, \emph{Linear representations of finite groups}, translated from the French by L. L. Scott, Graduate Texts in Mathematics, vol. 42, Springer, New York, 1977.

\bibitem{Shimura1971}
G. Shimura, \emph{Introduction to the arithmetic theory of automorphic functions}, Publications of the Mathematical Society of Japan, vol. 11, Iwanami Shoten, Tokyo; Princeton University Press, Princeton, NJ, 1971.

\bibitem{Shu2025}
J. Shu, \emph{Quadratic spaces and Selmer groups of abelian varieties with multiplication}, preprint, arXiv:2504.21272 [math.NT] (2025).

\bibitem{Stein2007}
W. Stein, \emph{Modular forms, a computational approach}, with an appendix by P. E. Gunnells, Graduate Studies in Mathematics, vol. 79, American Mathematical Society, Providence, RI, 2007.

\bibitem{Tate1967}
J. T. Tate, \emph{Global class field theory}, in: \emph{Algebraic number theory} (J. W. S. Cassels and A. Fr\"ohlich, eds.), Academic Press, London, 1967, pp. 162--203.

\end{thebibliography}
\end{document}